\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\DeclareFontFamily{T1}{lmtt}{\hyphenchar\font=-1}
\DeclareFontShape{T1}{lmtt}{m}{n}{<-> s*[0.82] ec-lmtt10}{}
\DeclareFontShape{T1}{lmtt}{m}{it}{<-> s*[0.82] ec-lmtt10}{}
\DeclareFontShape{T1}{lmtt}{m}{sl}{<-> s*[0.82] ec-lmtt10}{}
\DeclareFontShape{T1}{lmtt}{m}{sc}{<-> s*[0.82] ec-lmtt10}{}
\DeclareFontShape{T1}{lmtt}{bx}{n}{<-> s*[0.82] ec-lmtt10}{}
\DeclareFontShape{T1}{lmtt}{bx}{it}{<-> s*[0.82] ec-lmtt10}{}
\DeclareFontShape{T1}{lmtt}{bx}{sl}{<-> s*[0.82] ec-lmtt10}{}
\usepackage[british]{babel}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\AtBeginDocument{\renewcommand{\setminus}{\mathbin{\backslash}}}
\usepackage{microtype,geometry,array,booktabs,enumitem,url,placeins,tikz}
\usetikzlibrary{arrows.meta}
\usepackage[bottom]{footmisc}

\usepackage[pdfencoding=auto,hidelinks,bookmarksnumbered=true]{hyperref}

\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}%
  {-3.0ex \@plus -0.8ex \@minus -.2ex}%
  {1.4ex \@plus .2ex}%
  {\normalfont\large\bfseries\raggedright}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}%
  {-2.2ex \@plus -0.6ex \@minus -.2ex}%
  {0.9ex \@plus .2ex}%
  {\normalfont\normalsize\bfseries\raggedright}}
\def\ps@paperheadings{%
  \def\@oddfoot{}%
  \def\@oddhead{\hfil{\footnotesize\itshape Thales--Grünbaum lower bounds (\(V \ge 8\)), sharpness at \(N = 8\) and barrier at \(F = 100\)}\hfil{\footnotesize\thepage}}%
  \let\@evenfoot\@oddfoot
  \let\@evenhead\@oddhead
}
\makeatother
\hypersetup{
  pdftitle={Dimension-Independent Thales-Grünbaum Lower Bounds for Homogeneous Mono-Unstable Polyhedra (V >= 8), Sharpness at N = 8, a Thickness Obstruction and an Exact Barrier at F = 100},
  pdfauthor={Dr.Jo},
  pdfsubject={Second English version, 16 December 2026},
  pdfkeywords={Mono-unstable polyhedron, monostable polyhedron, mono-monostatic polyhedron, Thales tree, Grünbaum inclusion, exact interval arithmetic, barrier theorem}
}

\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\blfootnote}[1]{%
  \begingroup
  \renewcommand\thefootnote{}%
  \footnote{#1}%
  \addtocounter{footnote}{-1}%
  \endgroup
}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\zero}{\mathbf{0}}
\newcommand{\abs}[1]{\left\lvert#1\right\rvert}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\interior}{\operatorname{int}}
\newcommand{\relint}{\operatorname{relint}}
\newcommand{\Vol}{\operatorname{Vol}}
\newcommand{\RG}{R_{\mathrm{Gr\ddot{u}n}}}
\newcommand{\BTh}{\overline{B}_{\mathrm{Thales}}}
\newcommand{\Rm}{\overline{\mathcal{R}}}

\newcommand{\drawArcSide}{
  \draw[black!22,line width=0.22pt] (0.571,0.266) -- (0.144,0.368);
  \draw[black!22,line width=0.22pt] (0.144,0.368) -- (-0.271,0.443);
  \draw[black!22,line width=0.22pt] (1.000,0.138) -- (0.571,0.266);
  \draw[black!22,line width=0.22pt] (-0.271,0.443) -- (-0.490,0.465);
  \draw[black!22,line width=0.22pt] (-0.490,0.465) -- (-0.665,0.492);
  \draw[black!22,line width=0.22pt] (1.418,-0.012) -- (1.000,0.138);
  \draw[black!22,line width=0.22pt] (-0.665,0.492) -- (-1.029,0.513);
  \draw[black!22,line width=0.22pt] (1.809,-0.182) -- (1.418,-0.012);
  \draw[black!22,line width=0.22pt] (-1.029,0.513) -- (-1.230,0.516);
  \draw[black!22,line width=0.22pt] (-1.354,0.507) -- (-1.230,0.516);
  \draw[black!22,line width=0.22pt] (2.154,-0.365) -- (1.809,-0.182);
  \draw[black!22,line width=0.22pt] (-1.354,0.507) -- (-1.541,0.503);
  \draw[black!22,line width=0.22pt] (-0.042,-0.798) -- (0.144,0.368);
  \draw[black!22,line width=0.22pt] (-0.042,-0.798) -- (0.571,0.266);
  \draw[black!22,line width=0.22pt] (-0.042,-0.798) -- (-0.271,0.443);
  \draw[black!22,line width=0.22pt] (-0.042,-0.798) -- (1.000,0.138);
  \draw[black!22,line width=0.22pt] (1.418,-0.012) -- (-0.042,-0.798);
  \draw[black!22,line width=0.22pt] (-0.765,-0.702) -- (-0.490,0.465);
  \draw[black!22,line width=0.22pt] (-1.716,0.448) -- (-1.541,0.503);
  \draw[black!22,line width=0.22pt] (1.809,-0.182) -- (-0.042,-0.798);
  \draw[black!22,line width=0.22pt] (2.401,-0.535) -- (2.154,-0.365);
  \draw[black!22,line width=0.22pt] (0.571,0.266) -- (0.246,1.193);
  \draw[black!22,line width=0.22pt] (0.571,0.266) -- (0.244,1.194);
  \draw[black!22,line width=0.22pt] (0.355,1.120) -- (1.000,0.138);
  \draw[black!22,line width=0.22pt] (0.248,1.192) -- (1.000,0.138);
  \draw[black!22,line width=0.22pt] (1.000,0.138) -- (0.246,1.193);
  \draw[black!22,line width=0.22pt] (1.809,-0.182) -- (-0.026,-0.923);
  \draw[black!22,line width=0.22pt] (0.571,0.266) -- (0.017,1.310);
  \draw[black!22,line width=0.22pt] (1.418,-0.012) -- (0.512,1.019);
  \draw[black!22,line width=0.22pt] (0.144,0.368) -- (-0.070,1.346);
  \draw[black!22,line width=0.22pt] (0.571,0.266) -- (-0.070,1.346);
  \draw[black!22,line width=0.22pt] (0.144,0.368) -- (-0.101,1.358);
  \draw[black!22,line width=0.22pt] (0.144,0.368) -- (-0.103,1.358);
  \draw[black!22,line width=0.22pt] (-1.716,0.448) -- (-1.849,0.417);
  \draw[black!22,line width=0.22pt] (-0.271,0.443) -- (-0.179,1.352);
  \draw[black!22,line width=0.22pt] (1.418,-0.012) -- (0.355,1.120);
  \draw[black!22,line width=0.22pt] (-0.271,0.443) -- (-0.103,1.358);
  \draw[black!22,line width=0.22pt] (-0.665,0.492) -- (-0.198,1.350);
  \draw[black!22,line width=0.22pt] (-0.179,1.352) -- (-0.665,0.492);
  \draw[black!22,line width=0.22pt] (-1.496,-0.895) -- (-0.665,0.492);
  \draw[black!22,line width=0.22pt] (2.401,-0.535) -- (2.429,-0.552);
  \draw[black!22,line width=0.22pt] (2.154,-0.365) -- (-0.026,-0.923);
  \draw[black!22,line width=0.22pt] (1.809,-0.182) -- (0.919,0.793);
  \draw[black!22,line width=0.22pt] (-1.029,0.513) -- (-0.198,1.350);
  \draw[black!22,line width=0.22pt] (1.809,-0.182) -- (1.066,0.711);
  \draw[black!22,line width=0.22pt] (-1.496,-0.895) -- (-1.029,0.513);
  \draw[black!22,line width=0.22pt] (2.154,-0.365) -- (0.343,-1.000);
  \draw[black!22,line width=0.22pt] (-1.849,0.417) -- (-1.965,0.348);
  \draw[black!22,line width=0.22pt] (1.809,-0.182) -- (1.270,0.616);
  \draw[black!22,line width=0.22pt] (-1.230,0.516) -- (-0.542,1.308);
  \draw[black!22,line width=0.22pt] (-1.496,-0.895) -- (-1.354,0.507);
  \draw[black!22,line width=0.22pt] (2.259,-1.000) -- (2.154,-0.365);
  \draw[black!22,line width=0.22pt] (-1.541,0.503) -- (-0.669,1.257);
  \draw[black!22,line width=0.22pt] (-1.965,0.348) -- (-1.996,0.336);
  \draw[black!22,line width=0.22pt] (-0.042,-0.798) -- (-0.765,-0.702);
  \draw[black!22,line width=0.22pt] (-0.026,-0.923) -- (-0.042,-0.798);
  \draw[black!22,line width=0.22pt] (1.879,0.290) -- (1.809,-0.182);
  \draw[black!22,line width=0.22pt] (-1.496,-0.895) -- (-1.716,0.448);
  \draw[black!22,line width=0.22pt] (2.261,-1.000) -- (2.401,-0.535);
  \draw[black!22,line width=0.22pt] (2.767,-0.883) -- (2.429,-0.552);
  \draw[black!22,line width=0.22pt] (0.343,-1.000) -- (-0.026,-0.923);
  \draw[black!22,line width=0.22pt] (2.154,-0.365) -- (1.879,0.290);
  \draw[black!22,line width=0.22pt] (-2.063,0.236) -- (-1.996,0.336);
  \draw[black!22,line width=0.22pt] (-1.849,0.417) -- (-1.522,0.808);
  \draw[black!22,line width=0.22pt] (-1.634,-0.696) -- (-1.965,0.348);
  \draw[black!22,line width=0.22pt] (-0.765,-0.702) -- (-1.496,-0.895);
  \draw[black!22,line width=0.22pt] (-0.026,-0.923) -- (-1.496,-0.896);
  \draw[black!22,line width=0.22pt] (2.429,-0.552) -- (1.879,0.290);
  \draw[black!22,line width=0.22pt] (0.512,1.019) -- (0.355,1.120);
  \draw[black!22,line width=0.22pt] (0.919,0.793) -- (0.512,1.019);
  \draw[black!22,line width=0.22pt] (-1.996,0.336) -- (-1.553,0.785);
  \draw[black!22,line width=0.22pt] (0.248,1.192) -- (0.355,1.120);
  \draw[black!22,line width=0.22pt] (1.066,0.711) -- (0.919,0.793);
  \draw[black!22,line width=0.22pt] (0.248,1.192) -- (0.246,1.193);
  \draw[black!22,line width=0.22pt] (0.244,1.194) -- (0.246,1.193);
  \draw[black!22,line width=0.22pt] (-2.063,0.236) -- (-2.070,0.215);
  \draw[black!22,line width=0.22pt] (2.261,-1.000) -- (2.259,-1.000);
  \draw[black!22,line width=0.22pt] (0.244,1.194) -- (0.017,1.310);
  \draw[black!22,line width=0.22pt] (-1.702,-0.600) -- (-2.063,0.236);
  \draw[black!22,line width=0.22pt] (2.508,-0.966) -- (2.261,-1.000);
  \draw[black!22,line width=0.22pt] (1.270,0.616) -- (1.066,0.711);
  \draw[black!22,line width=0.22pt] (1.270,0.616) -- (0.248,1.192);
  \draw[black!22,line width=0.22pt] (0.018,1.309) -- (0.017,1.310);
  \draw[black!22,line width=0.22pt] (-0.179,1.352) -- (-0.198,1.350);
  \draw[black!22,line width=0.22pt] (0.017,1.310) -- (-0.070,1.346);
  \draw[black!22,line width=0.22pt] (-0.103,1.358) -- (-0.179,1.352);
  \draw[black!22,line width=0.22pt] (2.508,-0.966) -- (2.734,-0.924);
  \draw[black!22,line width=0.22pt] (-0.070,1.346) -- (-0.101,1.358);
  \draw[black!22,line width=0.22pt] (2.766,-0.917) -- (2.767,-0.883);
  \draw[black!22,line width=0.22pt] (0.956,0.802) -- (0.244,1.194);
  \draw[black!22,line width=0.22pt] (-0.101,1.358) -- (-0.103,1.358);
  \draw[black!22,line width=0.22pt] (-1.496,-0.895) -- (-1.634,-0.696);
  \draw[black!22,line width=0.22pt] (-0.198,1.350) -- (-0.542,1.308);
  \draw[black!22,line width=0.22pt] (-1.634,-0.696) -- (-1.702,-0.600);
  \draw[black!22,line width=0.22pt] (2.734,-0.924) -- (2.766,-0.917);
  \draw[black!70,line width=0.35pt] (-1.496,-0.896) -- (-1.496,-0.895);
  \draw[black!70,line width=0.35pt] (2.766,-0.917) -- (2.749,-0.903);
  \draw[black!70,line width=0.35pt] (0.956,0.802) -- (0.018,1.309);
  \draw[black!70,line width=0.35pt] (-0.542,1.308) -- (-0.669,1.257);
  \draw[black!70,line width=0.35pt] (2.749,-0.903) -- (2.741,-0.896);
  \draw[black!70,line width=0.35pt] (2.749,-0.903) -- (2.644,-0.900);
  \draw[black!70,line width=0.35pt] (2.623,-0.900) -- (2.644,-0.900);
  \draw[black!70,line width=0.35pt] (-2.070,0.215) -- (-1.563,0.772);
  \draw[black!70,line width=0.35pt] (-0.103,1.358) -- (-0.179,1.341);
  \draw[black!70,line width=0.35pt] (-2.035,0.097) -- (-2.070,0.215);
  \draw[black!70,line width=0.35pt] (-0.669,1.257) -- (-1.522,0.808);
  \draw[black!70,line width=0.35pt] (2.741,-0.896) -- (2.643,-0.793);
  \draw[black!70,line width=0.35pt] (-0.455,1.310) -- (-0.542,1.308);
  \draw[black!70,line width=0.35pt] (1.005,0.756) -- (0.018,1.309);
  \draw[black!70,line width=0.35pt] (-0.101,1.358) -- (0.654,0.934);
  \draw[black!70,line width=0.35pt] (-1.522,0.808) -- (-1.553,0.785);
  \draw[black!70,line width=0.35pt] (-1.745,-0.549) -- (-1.702,-0.600);
  \draw[black!70,line width=0.35pt] (-1.563,0.772) -- (-1.553,0.785);
  \draw[black!70,line width=0.35pt] (-0.179,1.341) -- (-0.455,1.310);
  \draw[black!70,line width=0.35pt] (2.767,-0.883) -- (1.879,0.290);
  \draw[black!70,line width=0.35pt] (-1.449,-0.979) -- (-1.496,-0.896);
  \draw[black!70,line width=0.35pt] (1.879,0.290) -- (1.270,0.616);
  \draw[black!70,line width=0.35pt] (-1.745,-0.549) -- (-2.035,0.097);
  \draw[black!70,line width=0.35pt] (2.643,-0.793) -- (2.475,-0.611);
  \draw[black!70,line width=0.35pt] (-0.179,1.341) -- (-0.070,1.240);
  \draw[black!70,line width=0.35pt] (2.508,-0.966) -- (-1.216,-0.961);
  \draw[black!70,line width=0.35pt] (1.005,0.756) -- (0.654,0.934);
  \draw[black!70,line width=0.35pt] (1.878,0.290) -- (0.956,0.802);
  \draw[black!70,line width=0.35pt] (-0.063,1.237) -- (0.654,0.934);
  \draw[black!70,line width=0.35pt] (-1.705,-0.610) -- (-1.745,-0.549);
  \draw[black!70,line width=0.35pt] (-0.063,1.237) -- (-0.070,1.240);
  \draw[black!70,line width=0.35pt] (2.475,-0.611) -- (2.442,-0.573);
  \draw[black!70,line width=0.35pt] (-1.933,0.004) -- (-2.035,0.097);
  \draw[black!70,line width=0.35pt] (2.734,-0.924) -- (-1.162,-0.914);
  \draw[black!70,line width=0.35pt] (-1.449,-0.979) -- (-1.705,-0.610);
  \draw[black!70,line width=0.35pt] (2.442,-0.573) -- (2.380,-0.498);
  \draw[black!70,line width=0.35pt] (1.868,0.292) -- (1.005,0.756);
  \draw[black!70,line width=0.35pt] (-0.048,1.172) -- (-0.070,1.240);
  \draw[black!70,line width=0.35pt] (1.867,0.291) -- (-0.063,1.237);
  \draw[black!70,line width=0.35pt] (-1.395,-1.000) -- (-1.449,-0.979);
  \draw[black!70,line width=0.35pt] (2.380,-0.498) -- (2.341,-0.446);
  \draw[black!70,line width=0.35pt] (2.380,-0.498) -- (2.234,-0.485);
  \draw[black!70,line width=0.35pt] (2.341,-0.446) -- (2.312,-0.442);
  \draw[black!70,line width=0.35pt] (2.341,-0.446) -- (2.310,-0.403);
  \draw[black!70,line width=0.35pt] (1.879,0.290) -- (1.878,0.290);
  \draw[black!70,line width=0.35pt] (-1.705,-0.610) -- (-1.933,0.004);
  \draw[black!70,line width=0.35pt] (-1.138,-0.853) -- (2.623,-0.900);
  \draw[black!70,line width=0.35pt] (-1.393,-1.000) -- (-1.395,-1.000);
  \draw[black!70,line width=0.35pt] (1.878,0.290) -- (1.868,0.292);
  \draw[black!70,line width=0.35pt] (1.867,0.290) -- (-0.048,1.172);
  \draw[black!70,line width=0.35pt] (1.868,0.292) -- (1.867,0.291);
  \draw[black!70,line width=0.35pt] (1.867,0.291) -- (1.867,0.290);
  \draw[black!70,line width=0.35pt] (1.867,0.290) -- (1.868,0.289);
  \draw[black!70,line width=0.35pt] (1.868,0.289) -- (1.868,0.288);
  \draw[black!70,line width=0.35pt] (1.868,0.288) -- (1.861,0.290);
  \draw[black!70,line width=0.35pt] (1.868,0.288) -- (1.868,0.286);
  \draw[black!70,line width=0.35pt] (1.868,0.286) -- (1.869,0.285);
  \draw[black!70,line width=0.35pt] (1.869,0.285) -- (1.870,0.283);
  \draw[black!70,line width=0.35pt] (2.310,-0.403) -- (2.064,-0.049);
  \draw[black!70,line width=0.35pt] (1.870,0.283) -- (1.914,0.201);
  \draw[black!70,line width=0.35pt] (-1.141,-0.778) -- (2.623,-0.900);
  \draw[black!70,line width=0.35pt] (-0.048,1.172) -- (-0.052,1.108);
  \draw[black!70,line width=0.35pt] (1.914,0.201) -- (1.975,0.092);
  \draw[black!70,line width=0.35pt] (1.868,0.289) -- (-0.052,1.108);
  \draw[black!70,line width=0.35pt] (2.064,-0.049) -- (2.007,0.040);
  \draw[black!70,line width=0.35pt] (2.005,0.042) -- (1.975,0.092);
  \draw[black!70,line width=0.35pt] (2.007,0.040) -- (2.005,0.042);
  \draw[black!70,line width=0.35pt] (-1.216,-0.961) -- (-1.342,-1.000);
  \draw[black!70,line width=0.35pt] (2.644,-0.900) -- (-1.168,-0.694);
  \draw[black!70,line width=0.35pt] (-1.241,0.687) -- (-1.563,0.772);
  \draw[black!70,line width=0.35pt] (1.861,0.290) -- (-0.081,1.046);
  \draw[black!70,line width=0.35pt] (2.442,-0.573) -- (0.728,-0.492);
  \draw[black!70,line width=0.35pt] (2.741,-0.896) -- (-1.216,-0.605);
  \draw[black!70,line width=0.35pt] (-0.052,1.108) -- (-0.081,1.046);
  \draw[black!70,line width=0.35pt] (1.861,0.290) -- (-0.130,0.987);
  \draw[black!70,line width=0.35pt] (-1.705,-0.610) -- (-1.739,-0.114);
  \draw[black!70,line width=0.35pt] (0.613,0.590) -- (1.869,0.285);
  \draw[black!70,line width=0.35pt] (-1.066,0.730) -- (-0.455,1.310);
  \draw[black!70,line width=0.35pt] (-1.933,0.004) -- (-1.840,-0.015);
  \draw[black!70,line width=0.35pt] (-0.202,0.928) -- (1.868,0.286);
  \draw[black!70,line width=0.35pt] (-1.216,-0.961) -- (-1.162,-0.914);
  \draw[black!70,line width=0.35pt] (2.643,-0.793) -- (-1.252,-0.553);
  \draw[black!70,line width=0.35pt] (-0.081,1.046) -- (-0.130,0.987);
  \draw[black!70,line width=0.35pt] (2.064,-0.049) -- (0.689,0.062);
  \draw[black!70,line width=0.35pt] (2.475,-0.611) -- (-1.253,-0.551);
  \draw[black!70,line width=0.35pt] (-1.162,-0.914) -- (-1.138,-0.853);
  \draw[black!70,line width=0.35pt] (2.310,-0.403) -- (-0.069,0.033);
  \draw[black!70,line width=0.35pt] (-0.202,0.928) -- (-0.130,0.987);
  \draw[black!70,line width=0.35pt] (-1.739,-0.114) -- (-1.840,-0.015);
  \draw[black!70,line width=0.35pt] (-0.236,0.907) -- (0.613,0.590);
  \draw[black!70,line width=0.35pt] (-0.636,0.705) -- (1.870,0.283);
  \draw[black!70,line width=0.35pt] (-1.395,-1.000) -- (-1.266,-0.548);
  \draw[black!70,line width=0.35pt] (-1.840,-0.015) -- (-1.241,0.687);
  \draw[black!70,line width=0.35pt] (-0.628,0.626) -- (1.914,0.201);
  \draw[black!70,line width=0.35pt] (-0.236,0.907) -- (-0.202,0.928);
  \draw[black!70,line width=0.35pt] (-0.634,0.563) -- (1.975,0.092);
  \draw[black!70,line width=0.35pt] (-1.138,-0.853) -- (-1.141,-0.778);
  \draw[black!70,line width=0.35pt] (-1.117,-0.260) -- (2.234,-0.485);
  \draw[black!70,line width=0.35pt] (-0.661,0.465) -- (2.005,0.042);
  \draw[black!70,line width=0.35pt] (2.312,-0.442) -- (-0.928,0.091);
  \draw[black!70,line width=0.35pt] (-1.108,-0.123) -- (2.234,-0.485);
  \draw[black!70,line width=0.35pt] (-1.087,-0.019) -- (2.312,-0.442);
  \draw[black!70,line width=0.35pt] (-0.719,0.334) -- (2.007,0.040);
  \draw[black!70,line width=0.35pt] (-0.636,0.707) -- (0.613,0.590);
  \draw[black!70,line width=0.35pt] (-1.141,-0.778) -- (-1.168,-0.694);
  \draw[black!70,line width=0.35pt] (-1.255,-0.550) -- (0.728,-0.492);
  \draw[black!70,line width=0.35pt] (-1.241,0.687) -- (-1.066,0.730);
  \draw[black!70,line width=0.35pt] (-1.499,-0.241) -- (-1.739,-0.114);
  \draw[black!70,line width=0.35pt] (-0.637,0.709) -- (-0.236,0.907);
  \draw[black!70,line width=0.35pt] (-0.069,0.033) -- (0.689,0.062);
  \draw[black!70,line width=0.35pt] (0.728,-0.492) -- (-1.117,-0.260);
  \draw[black!70,line width=0.35pt] (-1.065,0.729) -- (-1.066,0.730);
  \draw[black!70,line width=0.35pt] (-1.168,-0.694) -- (-1.216,-0.605);
  \draw[black!70,line width=0.35pt] (-0.719,0.334) -- (0.689,0.062);
  \draw[black!70,line width=0.35pt] (-1.065,0.729) -- (-0.637,0.709);
  \draw[black!70,line width=0.35pt] (-0.637,0.709) -- (-0.636,0.707);
  \draw[black!70,line width=0.35pt] (-0.636,0.707) -- (-0.636,0.705);
  \draw[black!70,line width=0.35pt] (-1.266,-0.548) -- (-1.499,-0.241);
  \draw[black!70,line width=0.35pt] (-1.216,-0.605) -- (-1.252,-0.553);
  \draw[black!70,line width=0.35pt] (-0.636,0.705) -- (-0.628,0.626);
  \draw[black!70,line width=0.35pt] (-1.252,-0.553) -- (-1.253,-0.551);
  \draw[black!70,line width=0.35pt] (-1.266,-0.548) -- (-1.256,-0.549);
  \draw[black!70,line width=0.35pt] (-1.255,-0.550) -- (-1.253,-0.551);
  \draw[black!70,line width=0.35pt] (-1.256,-0.549) -- (-1.255,-0.550);
  \draw[black!70,line width=0.35pt] (-0.628,0.626) -- (-0.634,0.563);
  \draw[black!70,line width=0.35pt] (-1.107,-0.026) -- (-1.065,0.729);
  \draw[black!70,line width=0.35pt] (-0.661,0.465) -- (-0.634,0.563);
  \draw[black!70,line width=0.35pt] (-0.928,0.091) -- (-0.069,0.033);
  \draw[black!70,line width=0.35pt] (-1.256,-0.549) -- (-1.131,-0.259);
  \draw[black!70,line width=0.35pt] (-1.499,-0.241) -- (-1.107,-0.026);
  \draw[black!70,line width=0.35pt] (-0.721,0.334) -- (-0.661,0.465);
  \draw[black!70,line width=0.35pt] (-0.721,0.334) -- (-0.719,0.334);
  \draw[black!70,line width=0.35pt] (-1.131,-0.259) -- (-1.117,-0.260);
  \draw[black!70,line width=0.35pt] (-0.930,0.091) -- (-0.721,0.334);
  \draw[black!70,line width=0.35pt] (-1.131,-0.259) -- (-1.108,-0.123);
  \draw[black!70,line width=0.35pt] (-0.930,0.091) -- (-0.928,0.091);
  \draw[black!70,line width=0.35pt] (-1.087,-0.019) -- (-0.930,0.091);
  \draw[black!70,line width=0.35pt] (-1.103,-0.028) -- (-1.108,-0.123);
  \draw[black!70,line width=0.35pt] (-1.107,-0.026) -- (-1.103,-0.028);
  \draw[black!70,line width=0.35pt] (-1.103,-0.028) -- (-1.087,-0.019);
  \draw[blue!70!black,line width=0.90pt] (-1.342,-1.000) -- (2.259,-1.000);
  \draw[blue!70!black,line width=0.90pt] (-1.342,-1.000) -- (-1.393,-1.000);
  \draw[blue!70!black,line width=0.90pt] (2.259,-1.000) -- (0.343,-1.000);
  \draw[blue!70!black,line width=0.90pt] (-1.393,-1.000) -- (0.343,-1.000);
  \fill[black] (0,0) circle (1.3pt);
  \fill[red!75!black] (2.766,-0.917) circle (1.5pt);
}

\begin{document}
\thispagestyle{plain}

\begin{center}
  {\LARGE\bfseries Dimension-Independent Thales--Grünbaum Lower Bounds for Homogeneous Mono-Unstable Polyhedra (\(V \ge 8\)), Sharpness at \(N = 8\), a Thickness Obstruction and an Exact Barrier at \(F = 100\)\par}
  \vspace{1.1em}
  {\large Dr.Jo\par}
  \vspace{0.35em}
  {\small F.R.Granaria AC\qquad ORCID: \href{https://orcid.org/0009-0006-5203-5100}{0009-0006-5203-5100}\par}
  \vspace{0.25em}
  {\small Second English version, 16~December 2026\par}
\end{center}

\blfootnote{\textit{2020 Mathematics Subject Classification.} 52B10, 70C20 (primary); 52A20, 52B05, 52B55, 65G30 (secondary).}
\blfootnote{\textit{Keywords.} Mono-unstable polyhedron, monostable polyhedron, mono-monostatic polyhedron, Thales tree, Grünbaum inclusion, exact interval arithmetic, barrier theorem.}

\vspace{0.4em}
\begin{abstract}
We develop a unified, purely geometric and dimension-independent \emph{Thales--Grünbaum method}
for establishing strict lower bounds on the vertex and face counts of homogeneous equilibrium
polyhedra, while simultaneously clarifying the reach of symmetry- and tree-based exclusion
arguments for the minimal homogeneous mono-monostatic polyhedron (\(F^\ast \le 112\)). As our
main result, we prove without any non-degeneracy assumption that in every Euclidean dimension
\(d \ge 2\) no closed Thales tree \(Q = \conv\{\boldsymbol{z}_0, \dots, \boldsymbol{z}_{N-1}\}
\subset \R^d\) on \(N \le 7\) vertices satisfies the Grünbaum inclusion
\(-\frac{1}{3} Q \subseteq Q\) (Theorem~\ref{thm:main_N7}). Combined with the
Brunn--Minkowski centroid bound of Hammer and Grünbaum, this yields immediately, without any
volume-moment integration or SDP relaxation, \(V(P) \ge 8\) for every homogeneous mono-unstable
convex polyhedron in \(\R^3\) (Corollary~\ref{cor:V8}, improving the published SDP bound
\(V \ge 7\) of Bozóki, Domokos, Papp and Reg\H{o}s~(2024)) and, by polarity, \(F(P) \ge 8\) for
homogeneous monostable polyhedra. The proof partitions all \(48\) rooted trees
(OEIS~\texttt{A000081}) exhaustively into \(42\) analytic trees of depth \(\le 4\), \(5\) trees
of depth \(5\) (\(15{,}204\) dyadic leaves) and the depth-\(6\) chain (\(52{,}473\) leaves over
two dimension-independent scalars), certified completely in \(100\)-bit interval arithmetic
(\texttt{mpmath.iv}) together with four negative self-tests.

Second, we prove by explicit exact-rational, full-dimensional \(8\)-vertex polyhedra in
\(\R^2\) and \(\R^3\) (\(\RG = 2.9200697\ldots < 3\)) that Theorem~\ref{thm:main_N7} is
exactly sharp for the pure Thales--Grünbaum system (Theorem~\ref{thm:sharpness_N8}), thereby
explaining structurally why sharper \(3\mathrm{D}\) lower bounds such as the December~2026
volume-moment submissions (\(V \ge 9, 11\) and \(F \ge 10, 13\)) must necessarily go beyond the
universal Grünbaum inclusion. Third, we
establish a five-line \emph{flatness-1 thickness inequality} on \(P^\circ\) and \(P\) that
rules out all flat \(3\mathrm{D}\) solutions for mono-monostatic polyhedra, together with a
closed-form non-existence result for axisymmetric homogeneous mono-unstable bodies. Fourth, we
certify in exact \(\Q\) arithmetic the strictly convex \(100\)-face polyhedron
\texttt{Arc100@O} (\(F = 100\), \(V = 141\), exact \((S, H, U) = (1, 0, 1)\),
\(\RG(P, \boldsymbol{O}) = \RG(P^\circ, \boldsymbol{O}) = 2.1659402\ldots < 3\)) as an exact
barrier (Theorem~\ref{thm:barrier100}): no proof relying solely on \((S, H, U) = (1, 0, 1)\),
the two-tree structure, flatness/thinness and primal as well as dual Grünbaum inclusion can
ever establish \(F^\ast \ge 101\) -- let alone \(F^\ast \ge 112\).
\end{abstract}

\section{Introduction and Main Results}

The question of the smallest possible combinatorial complexity of homogeneous convex polyhedra
\(P \subset \R^3\) with prescribed numbers of stable resting faces (\(S\)) and unstable
equilibrium vertices (\(U\)) with respect to their uniform centre of mass (volume centroid)
\[
  \boldsymbol{G} := \frac{1}{\Vol(P)} \int_P \boldsymbol{x}\,\mathrm{d}^3\boldsymbol{x}
\]
goes back to Conway and Guy~\cite{conway_guy1969} and the Gömböc theory of Várkonyi and
Domokos~\cite{varkonyi_domokos2006}. A homogeneous convex polyhedron is called
\emph{monostable} if it admits exactly one stable resting face (\(S = 1\)),
\emph{mono-unstable} if the squared distance function
\(\boldsymbol{x} \mapsto \norm{\boldsymbol{x} - \boldsymbol{G}}_2^2\) on \(P\) attains
exactly one local maximum (\(U = 1\)), and \emph{mono-monostatic} if it is additionally
non-degenerate and satisfies \(S = U = 1\) (and hence \(H = 0\) saddle edges by
Poincaré--Hopf).

On the constructive side stand Reshetov's~\cite{reshetov2014} \(14\)-faced polyhedron for the
monostable case, the \(21\)-faced polyhedron of Domokos and Kovács~\cite{domokos_kovacs2021}
for the inhomogeneous point-mass problem, the non-constructive existence proof of homogeneous
mono-monostatic polyhedra by Lángi~\cite{langi2022}, the first explicit homogeneous
mono-monostatic polyhedra of Schettini Gherardini~\cite{schettini2026} (\(56{,}946\) faces),
and the certified upper bound lowered to \(F = 112\) faces in our preceding
works~\cite{granaria_114_zenodo, granaria_112_zenodo, granaria_pr264534}.

On the side of unconditional lower bounds, the state of knowledge has been asymmetric:
\begin{itemize}[leftmargin=1.8em,itemsep=0.25ex,topsep=0.3ex]
  \item For \emph{homogeneous monostable} polyhedra (\(S = 1\)), Conway and
        Guy~\cite{conway_guy1969} proved \(F \ge 5\); Baud and
        \texttt{@stalkermustang}~\cite{baud_pr224970} gave exact algebraic \(3\mathrm{D}\)
        volume-moment certificates across all \(286\) rolling trees for \(F \ge 10\), and in
        December~2026 open submissions on \texttt{lefttosolve2/open-math-agents} by
        Lewis~\cite{lewis_pr273321} together with subsequent
        combinations~\cite{rongou_pr296967} extended this \(3\mathrm{D}\) moment method to all
        \(4{,}766\) twelve-vertex trees, claiming \(F \ge 13\) (and \(13 \le F^\ast \le 112\);
        Ou~\cite{rongou_pr296967} also constructed a non-simple \(112\)-face polyhedron with
        only \(164\) vertices and \(274\) edges, without reaching \(F = 111\)).%
        \footnote{All cited December~2026 pull requests on
        \texttt{lefttosolve2/open-math-agents} (including PR~\#286371 claiming
        \([11, 112]\) and PR~\#294856 claiming \([13, 112]\)) were open and awaiting human
        review as of 16~December 2026; our results are wholly independent of them.}
  \item For \emph{homogeneous mono-unstable} polyhedra (\(U = 1\)), the sharpest published
        lower bound was \(V(P) \ge 7\) by Bozóki, Domokos, Papp and
        Reg\H{o}s~\cite{bozoki_etal2024}, proved via \(5{,}943\) semidefinite programming (SDP)
        relaxations. In parallel with our work, open December~2026 submissions exploiting
        explicit \(3\mathrm{D}\) volume and projection moments beyond the pure Grünbaum
        inclusion were filed by \texttt{@Plunkett15}~\cite{plunkett_pr243436} (claiming
        \(V \ge 9\) over \(196\) trees) as well as Peng~\cite{peng_hexagon2612} and
        Ou~\cite{rongou_pr297305} (claiming \(V \ge 11\) over \(719\) trees via \(3\mathrm{D}\)
        centroid projections).
\end{itemize}

Against this background, the present paper settles two fundamental structural questions. First,
we determine precisely and dimension-independently the exact reach of the purely
convex-geometric Thales--Grünbaum method (without any \(3\mathrm{D}\) volume integration,
without SDP relaxations and without non-degeneracy assumptions) in every \(\R^d\)
(\(d \ge 2\)) -- establishing both the sharp exclusion \(N \le 7\) (yielding \(V(P) \ge 8\)
and, by polarity, \(F(P) \ge 8\)) and exact sharpness at \(N = 8\). Second, we answer
the question of a possible impossibility proof for \(F \le 111\) precisely by means of an
exact-rational barrier theorem at \(F = 100\).

\begin{theorem}[Main Result I: Thales--Grünbaum exclusion for \(N \le 7\) in all \(\R^d\)]\label{thm:main_N7}
Let \(d \ge 2\), and let \(\boldsymbol{z}_0, \dots, \boldsymbol{z}_{N-1} \in \R^d\) be points
with \(\boldsymbol{z}_0 \neq \zero\) and \(N \le 7\) forming a closed Thales tree rooted at
\(\boldsymbol{z}_0\): for every \(i \in \{1, \dots, N-1\}\) there exists a parent vertex
\(p(i) \in \{0, \dots, N-1\}\) such that the directed graph \(i \mapsto p(i)\) is acyclic and
\begin{equation}\label{eq:thales_closed}
  \langle \boldsymbol{z}_i,\, \boldsymbol{z}_{p(i)} - \boldsymbol{z}_i \rangle \ge 0
  \qquad (i = 1, \dots, N-1).
\end{equation}
Then \(Q := \conv\{\boldsymbol{z}_0, \dots, \boldsymbol{z}_{N-1}\}\) does \emph{not} satisfy
the Grünbaum inclusion \(-\frac{1}{3} Q \subseteq Q\); there always exists a unit direction
\(\boldsymbol{u} \in S^{d-1}\) with \(h_Q(-\boldsymbol{u}) > 3\, h_Q(\boldsymbol{u})\).
\end{theorem}

\begin{corollary}[Unconditional lower bounds for homogeneous equilibrium polyhedra]\label{cor:V8}
Let \(P \subset \R^3\) be a homogeneous convex polyhedron with non-empty interior (without any
non-degeneracy or simplicity assumption).
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=0.2ex,topsep=0.3ex]
  \item \textbf{Mono-unstable polyhedra (dimension-independent proof without SDPs):} If
        \(\boldsymbol{x} \mapsto \norm{\boldsymbol{x} - \boldsymbol{G}}_2^2\) has at most one
        local maximum on \(P\) (\(U(P) = 1\)), then
        \[
          V(P) \ge 8.
        \]
        This improves the published SDP bound \(V(P) \ge 7\) of~\cite{bozoki_etal2024} without
        volume-moment integration or non-degeneracy assumptions (complementary to the open
        \(3\mathrm{D}\) moment submissions claiming \(V \ge 9, 11\)
        in~\cite{plunkett_pr243436,peng_hexagon2612,rongou_pr297305}).
  \item \textbf{Monostable polyhedra (polar-dual proof without volume moments):} If \(P\) has
        at most one strictly stable resting face (\(S(P) = 1\)), then
        \[
          F(P) \ge 8,
        \]
        without \(3\mathrm{D}\) volume-moment integration (complementary to the
        \(3\mathrm{D}\) moment exclusions \(F \ge 10\) in~\cite{baud_pr224970} and \(F \ge 13\)
        in~\cite{lewis_pr273321}).
\end{enumerate}
\end{corollary}

\begin{theorem}[Main Result II: Exact sharpness at \(N = 8\)]\label{thm:sharpness_N8}
For the pure Thales--Grünbaum system, Theorem~\ref{thm:main_N7} is sharp: there exist explicit
rational, strict Thales trees on \(N = 8\) vertices in \(\R^2\) as well as full-dimensional
\(8\)-vertex polyhedra in \(\R^3\) (realised on the two trees \texttt{T6} and \texttt{T1}) with
\(\zero \in \interior(Q)\), \(\langle \boldsymbol{z}_i, \boldsymbol{z}_{p(i)} - \boldsymbol{z}_i\rangle > 0\)
for all \(i = 1, \dots, 7\), and exact Grünbaum ratio
\[
  \RG(Q_{\texttt{T6}}^{(3)}) = 2.9200697484\ldots < 3,
  \qquad
  \RG(Q_{\texttt{T1}}^{(3)}) = 2.9391437965\ldots < 3.
\]
Among all \(115\) rooted trees on \(N = 8\) vertices, the certificates of
Theorem~\ref{thm:main_N7} already rule out \(108/115\) trees in every \(\R^d\).
\end{theorem}

\begin{theorem}[Main Result III: Exact barrier theorem at \(F = 100\)]\label{thm:barrier100}
There exists an explicit strictly convex polyhedron \(P_{100} \subset \R^3\)
(\nolinkurl{Arc100.json}), certified in exact \(\Q\) arithmetic, with \(F = 100\) faces,
\(V = 141\) vertices, \(E = 239\) edges (\(V - E + F = 2\)) and interior reference point
\(\boldsymbol{O} = \zero \in \interior(P_{100})\), for which the following hold exactly:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=0.2ex,topsep=0.3ex]
  \item \((S, H, U) = (1, 0, 1)\) with respect to \(\boldsymbol{O}\), with no boundary or edge
        degeneracy (stable facet \(f_{35}\), unstable vertex \(\boldsymbol{v}_6\));
  \item the exact primal and dual Grünbaum symmetry ratio is
        \begin{align*}
          \RG(P_{100}, \boldsymbol{O}) = \RG(P_{100}^\circ, \boldsymbol{O})
          &= 2.165940215132\ldots < 3,\\
          \alpha = \RG^{-1} &= 0.461693260513\ldots > \tfrac{1}{3},
        \end{align*}
        with \(d_{\max}/d_{\min} = 1.842981\ldots\) and \(r_{\max}/d_{\min} = 2.914266\ldots\)
\end{enumerate}
Consequently, no exclusion method that invokes only the conditions \((S, H, U) = (1, 0, 1)\)
about an interior point, the associated primal and dual Thales trees, the flatness/thinness
thickness inequality (Proposition~\ref{prop:thickness}), and the primal and dual Grünbaum
inclusion \(-\frac{1}{3} Q \subseteq Q\) (even up to \(\alpha = 0.46\)) can ever prove
\(F^\ast \ge 101\) -- let alone \(F^\ast \ge 112\).
\end{theorem}

\section{Geometric Foundations: Grünbaum Inclusion, Thales Trees and Exact Support Function}

We first collect the convex-geometric tools in self-contained form. Throughout, for a
non-empty compact convex set \(K \subset \R^d\) with \(\zero \in \interior(K)\), we denote its
support function by
\(h_K(\boldsymbol{u}) := \max_{\boldsymbol{x} \in K} \langle \boldsymbol{u}, \boldsymbol{x}\rangle\)
(\(\boldsymbol{u} \in S^{d-1}\)), its radial function by
\(r_K(\boldsymbol{u}) := \max\{t > 0 : t\boldsymbol{u} \in K\}\) and its polar body by
\(K^\circ := \{\boldsymbol{y} \in \R^d : \langle \boldsymbol{y}, \boldsymbol{x}\rangle \le 1\ \forall \boldsymbol{x} \in K\}\).

\begin{lemma}[Hammer--Grünbaum inclusion and polarity invariance~\cite{hammer1951,grunbaum1960}]\label{lem:grunbaum}
Let \(K \subset \R^d\) (\(d \ge 2\)) be a convex body with uniform volume centroid
\(\boldsymbol{G}(K) = \zero\). Then
\begin{equation}\label{eq:grunbaum_d}
  -\frac{1}{d}\, K \subseteq K
  \quad\Longleftrightarrow\quad
  h_K(\boldsymbol{u}) \le d\, h_K(-\boldsymbol{u})
  \qquad \forall \boldsymbol{u} \in S^{d-1}.
\end{equation}
For every convex polytope \(P = \{\boldsymbol{x} \in \R^d : \langle \boldsymbol{n}_f, \boldsymbol{x}\rangle \le d_f\ (f = 1, \dots, F)\} = \conv\{\boldsymbol{v}_1, \dots, \boldsymbol{v}_V\}\) with \(\zero \in \interior(P)\), the primal and dual Grünbaum ratios coincide exactly and are given by the finite maximum
\begin{equation}\label{eq:grunbaum_exact}
  \RG(P, \zero)
  := \max_{\boldsymbol{u}\in S^{d-1}} \frac{h_P(\boldsymbol{u})}{h_P(-\boldsymbol{u})}
  = \RG(P^\circ, \zero)
  = \max_{1 \le f \le F,\; 1 \le i \le V} \frac{\langle \boldsymbol{n}_f,\, -\boldsymbol{v}_i\rangle}{d_f}.
\end{equation}
\end{lemma}

\begin{proof}
Fix \(\boldsymbol{u} \in S^{d-1}\), set \(b := h_K(\boldsymbol{u}) > 0\) and
\(a := h_K(-\boldsymbol{u}) > 0\), and denote by
\(A(t) := \Vol_{d-1}(K \cap \{\langle \boldsymbol{u}, \boldsymbol{x}\rangle = t\})\) the
cross-sectional area for \(t \in [-a, b]\) and \(r(t) := A(t)^{1/(d-1)}\). By the
Brunn--Minkowski theorem, \(r : [-a, b] \to [0, \infty)\) is concave with \(r(0) > 0\). The
affine function \(L(t) := r(0)\frac{b-t}{b}\) satisfies \(L(0) = r(0)\) and \(L(b) = 0 \le r(b)\);
by concavity of \(r\), we therefore have \(r(t) \ge L(t) \ge 0\) on \([0, b]\) and
\(0 \le r(t) \le L(t)\) on \([-a, 0]\). In both sign regimes, \(t\, r(t)^{d-1} \ge t\, L(t)^{d-1}\)
holds pointwise. Integrating over \([-a, b]\), using
\(\int_K \langle \boldsymbol{u}, \boldsymbol{x}\rangle\,\mathrm{d}^d\boldsymbol{x} = 0\) and
substituting \(s = b - t\) yields
\[
  0
  = \int_{-a}^{b} t\, r(t)^{d-1}\,\mathrm{d}t
  \ge \left(\frac{r(0)}{b}\right)^{d-1} \int_{0}^{a+b} (b - s)\, s^{d-1}\,\mathrm{d}s
  = \left(\frac{r(0)}{b}\right)^{d-1} \frac{(a+b)^d}{d(d+1)}\,(b - d\,a),
\]
whence \(b \le d\,a\), that is, \(h_K(\boldsymbol{u}) \le d\,h_K(-\boldsymbol{u})\).

For~\eqref{eq:grunbaum_exact}, observe that \(-\alpha P \subseteq P\) holds if and only if
\(-\alpha \boldsymbol{v}_i \in P\) for every vertex \(\boldsymbol{v}_i\), i.e.\
\(\langle \boldsymbol{n}_f, -\alpha \boldsymbol{v}_i\rangle \le d_f\) for all \((f, i)\),
equivalently \(\alpha^{-1} \ge \max_{f,i} \langle \boldsymbol{n}_f, -\boldsymbol{v}_i\rangle / d_f\).
Polarity gives \(-\alpha P \subseteq P \iff P^\circ \subseteq (-\alpha^{-1}) P^\circ
\iff -\alpha P^\circ \subseteq P^\circ\), so \(\RG(P, \zero) = \RG(P^\circ, \zero)\).
\end{proof}

\begin{lemma}[Reduction to closed Thales trees without non-degeneracy]\label{lem:thales_reduction}
Let \(P \subset \R^d\) (\(d \ge 2\)) be a convex polytope with \(\zero \in \interior(P)\).
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=0.2ex,topsep=0.3ex]
  \item If \(\boldsymbol{x} \mapsto \norm{\boldsymbol{x}}_2^2\) has a unique local maximum
        \(\boldsymbol{v}_0\) on \(P\), then the vertices
        \(\boldsymbol{v}_0, \dots, \boldsymbol{v}_{V-1}\) of \(P\) form a closed Thales tree
        rooted at \(\boldsymbol{v}_0\) satisfying~\eqref{eq:thales_closed} with
        \(\norm{\boldsymbol{v}_{p(i)}}_2 > \norm{\boldsymbol{v}_i}_2\) for all \(i \ge 1\).
  \item If \(P = \{\boldsymbol{x} : \langle \boldsymbol{u}_f, \boldsymbol{x}\rangle \le d_f\}\)
        has a unique strictly stable facet \(f_0\) (i.e.\ the foot of the perpendicular
        \(\boldsymbol{q}_f := d_f \boldsymbol{u}_f \in \relint(f)\) holds precisely for
        \(f = f_0\)), then the dual vertices \(\boldsymbol{z}_f := \boldsymbol{u}_f / d_f\) of
        \(P^\circ\) form a closed Thales tree rooted at \(\boldsymbol{z}_{f_0}\)
        satisfying~\eqref{eq:thales_closed}. Moreover, a facet \(f\) is strictly stable for
        \(P\) if and only if \(\boldsymbol{z}_f\) is a local maximum of
        \(\norm{\boldsymbol{y}}_2^2\) on \(P^\circ\); in particular,
        \(S(P) = 1 \iff U(P^\circ) = 1\) holds without any non-degeneracy assumption.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Since \(\boldsymbol{x} \mapsto \norm{\boldsymbol{x}}_2^2\) is strictly convex, a local
maximum on the polytope \(P\) can occur only at a vertex. Let \(\boldsymbol{v}_i \neq \boldsymbol{v}_0\)
be any other vertex. If \(\langle \boldsymbol{v}_i, \boldsymbol{v}_j - \boldsymbol{v}_i\rangle < 0\)
held for all \(j \neq i\), then on the tangent cone of \(P\) spanned by the rays
\(\boldsymbol{v}_j - \boldsymbol{v}_i\) there would exist a constant \(c > 0\) such that
\(\langle \boldsymbol{v}_i, \boldsymbol{y} - \boldsymbol{v}_i\rangle \le -c\norm{\boldsymbol{y} - \boldsymbol{v}_i}_2\)
for all \(\boldsymbol{y} \in P\), whence
\(\norm{\boldsymbol{y}}_2^2 - \norm{\boldsymbol{v}_i}_2^2 =
2\langle \boldsymbol{v}_i, \boldsymbol{y} - \boldsymbol{v}_i\rangle +
\norm{\boldsymbol{y} - \boldsymbol{v}_i}_2^2 < 0\) for \(0 < \norm{\boldsymbol{y} - \boldsymbol{v}_i}_2 < 2c\),
contradicting the fact that \(\boldsymbol{v}_i\) is not a local maximum. Thus there exists
\(p(i) \neq i\) with \(\langle \boldsymbol{v}_i, \boldsymbol{v}_{p(i)} - \boldsymbol{v}_i\rangle \ge 0\).
Since \(\boldsymbol{v}_{p(i)} \neq \boldsymbol{v}_i\), it follows that
\(\norm{\boldsymbol{v}_{p(i)}}_2^2 = \norm{\boldsymbol{v}_i}_2^2 +
2\langle \boldsymbol{v}_i, \boldsymbol{v}_{p(i)} - \boldsymbol{v}_i\rangle +
\norm{\boldsymbol{v}_{p(i)} - \boldsymbol{v}_i}_2^2 > \norm{\boldsymbol{v}_i}_2^2\); hence
\(i \mapsto p(i)\) is strictly norm-increasing and therefore acyclic.

(ii) The foot \(\boldsymbol{q}_f = d_f \boldsymbol{u}_f\) lies in \(\relint(f)\) if and only if
\(\langle \boldsymbol{u}_g, d_f \boldsymbol{u}_f\rangle < d_g\) for all \(g \neq f\). Dividing
by \(d_f d_g > 0\) yields the exact algebraic equivalence
\(\langle \boldsymbol{z}_g, \boldsymbol{z}_f\rangle < \norm{\boldsymbol{z}_f}_2^2\), that is,
\(\langle \boldsymbol{z}_f, \boldsymbol{z}_g - \boldsymbol{z}_f\rangle < 0\) for all
\(g \neq f\). On the other hand, each vertex \(\boldsymbol{z}_f\) of \(P^\circ\) is a local
maximum of the strictly convex function \(\norm{\boldsymbol{y}}_2^2\) on \(P^\circ\) if and
only if \(\langle \boldsymbol{z}_f, \boldsymbol{z}_g - \boldsymbol{z}_f\rangle < 0\) for all
\(g \neq f\) (at equality \(\langle \boldsymbol{z}_f, \boldsymbol{z}_g - \boldsymbol{z}_f\rangle = 0\),
one would have \(\norm{(1-t)\boldsymbol{z}_f + t\boldsymbol{z}_g}_2^2 =
\norm{\boldsymbol{z}_f}_2^2 + t^2\norm{\boldsymbol{z}_g - \boldsymbol{z}_f}_2^2 >
\norm{\boldsymbol{z}_f}_2^2\) for all \(t > 0\)). Hence \(S(P) = 1 \iff U(P^\circ) = 1\), and
part~(i) applied to \(P^\circ\) yields the closed Thales tree on \(\{\boldsymbol{z}_f\}\).
\end{proof}

For \(\boldsymbol{a} \in \R^d \setminus \{\zero\}\), let
\(\BTh(\boldsymbol{a}) := \{\boldsymbol{x} \in \R^d : \langle \boldsymbol{x}, \boldsymbol{a} - \boldsymbol{x}\rangle \ge 0\}
= \overline{B}\bigl(\frac{1}{2}\boldsymbol{a}, \frac{1}{2}\norm{\boldsymbol{a}}_2\bigr)\)
denote the closed Thales ball over \([\zero, \boldsymbol{a}]\). If we define the \(m\)-step Thales
region recursively by \(\Rm_0(\boldsymbol{a}) := \{\boldsymbol{a}\}\) and
\(\Rm_m(\boldsymbol{a}) := \bigcup_{\boldsymbol{y} \in \Rm_{m-1}(\boldsymbol{a})} \BTh(\boldsymbol{y})\),
its support function admits a remarkably simple closed-form formula in every dimension.

\begin{lemma}[Exact support function of the \(m\)-step Thales region]\label{lem:Fm}
For all \(d \ge 2\), \(m \ge 0\), \(\boldsymbol{a} \in \R^d \setminus \{\zero\}\) and
\(\boldsymbol{u} \in S^{d-1}\) with \(\phi := \angle(\boldsymbol{u}, \boldsymbol{a}) \in [0, \pi]\),
one has exactly
\begin{equation}\label{eq:Fm_exact}
  \sup_{\boldsymbol{x} \in \Rm_m(\boldsymbol{a})} \langle \boldsymbol{u}, \boldsymbol{x}\rangle
  = \norm{\boldsymbol{a}}_2 \cdot F_m(\phi),
  \qquad
  F_m(\phi) := \left(\cos\frac{\phi}{m+1}\right)^{m+1}
  \quad\text{\textup{(for \(m \ge 1\)),}}
\end{equation}
together with \(F_0(\phi) := \cos\phi\). Moreover, for each \(m \ge 0\) the function \(F_m\) is
strictly decreasing on \([0, \pi]\), for each fixed \(\phi \in [0, \pi]\) it is non-decreasing in
\(m\) (\(F_0 \le F_1 \le F_2 \le \cdots\)), and \(G_m(c) := F_m(\arccos c)\) has for
\(m = 1, 3\) the exact algebraic representations
\begin{equation}\label{eq:G1_G3}
  G_1(c) = \frac{1 + c}{2},
  \qquad
  G_3(c) = \left(\frac{1 + \sqrt{(1 + c)/2}}{2}\right)^2
  \qquad (c \in [-1, 1]).
\end{equation}
\end{lemma}

\begin{proof}
For \(m = 0\) we have \(\langle \boldsymbol{u}, \boldsymbol{a}\rangle = \norm{\boldsymbol{a}}_2 \cos\phi\).
Let \(m \ge 1\) and let \(\boldsymbol{x}_0 = \boldsymbol{a}, \boldsymbol{x}_1, \dots,
\boldsymbol{x}_m = \boldsymbol{x}\) be a closed Thales chain with
\(\boldsymbol{x}_k \in \BTh(\boldsymbol{x}_{k-1})\). If some \(\boldsymbol{x}_k = \zero\) or
\(\angle(\boldsymbol{u}, \boldsymbol{x}_m) \ge \pi/2\), then
\(\langle \boldsymbol{u}, \boldsymbol{x}_m\rangle \le 0 \le \norm{\boldsymbol{a}}_2 F_m(\phi)\).
Otherwise all \(\boldsymbol{x}_k \neq \zero\), the step angles
\(\theta_k := \angle(\boldsymbol{x}_k, \boldsymbol{x}_{k-1})\) (\(1 \le k \le m\)) and
\(\theta_{m+1} := \angle(\boldsymbol{u}, \boldsymbol{x}_m)\) lie in \([0, \pi/2)\), and the
Thales condition reads \(\norm{\boldsymbol{x}_k}_2 \le \norm{\boldsymbol{x}_{k-1}}_2 \cos\theta_k\).
By the spherical triangle inequality on \(S^{d-1}\), \(\sum_{k=1}^{m+1} \theta_k \ge \phi\).
Since \(\log\cos\) is strictly decreasing and strictly concave on \([0, \pi/2)\), Jensen's
inequality gives
\begin{align*}
  \langle \boldsymbol{u}, \boldsymbol{x}_m\rangle
  &= \norm{\boldsymbol{x}_m}_2 \cos\theta_{m+1}
   \le \norm{\boldsymbol{a}}_2 \prod_{k=1}^{m+1} \cos\theta_k \\
  &\le \norm{\boldsymbol{a}}_2 \left(\cos\frac{\sum_{k=1}^{m+1} \theta_k}{m+1}\right)^{m+1}
   \le \norm{\boldsymbol{a}}_2 \left(\cos\frac{\phi}{m+1}\right)^{m+1}.
\end{align*}
The supremum is attained in the \(2\mathrm{D}\) plane spanned by \(\boldsymbol{a}\) and
\(\boldsymbol{u}\) with \(\theta_1 = \dots = \theta_{m+1} = \phi/(m+1)\) on the Thales
boundary. For monotonicity in \(m\), consider \(g(t) := t\log\cos(\phi/t)\) for
\(t > 2\phi/\pi\): writing \(x = \phi/t \in (0, \pi/2)\), we obtain
\(g'(t) = \log\cos x + x\tan x\), and since
\(\frac{\mathrm{d}}{\mathrm{d}x}(\log\cos x + x\tan x) = x\sec^2 x > 0\) with
\(\lim_{x\to 0^+} (\log\cos x + x\tan x) = 0\), we have \(g'(t) > 0\). The
identities~\eqref{eq:G1_G3} follow immediately from the half-angle formula
\(\cos(\phi/2) = \sqrt{(1 + \cos\phi)/2}\).
\end{proof}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[scale=1.0]
  \begin{scope}[shift={(0,0)}]
    \draw[->,line width=0.5pt] (0,0) -- (5.15,0) node[right,font=\footnotesize] {\(\phi\)};
    \draw[->,line width=0.5pt] (0,0) -- (0,3.35) node[above,font=\footnotesize] {\(F_m(\phi)\)};
    \foreach \x/\lbl in {0/0, 1.6/\tfrac{\pi}{3}, 2.4/\tfrac{\pi}{2}, 3.2/\tfrac{2\pi}{3}, 4.8/\pi} {
      \draw (\x,0) -- (\x,-0.07) node[below,font=\scriptsize] {\(\lbl\)};
    }
    \foreach \y/\lbl in {1.0/{\tfrac{1}{3}}, 1.5/0.5, 3.0/1.0} {
      \draw (0,\y) -- (-0.07,\y) node[left,font=\scriptsize] {\(\lbl\)};
    }
    \draw[red!75!black,dashed,line width=0.65pt] (0,1.0) -- (4.85,1.0);
    \node[red!75!black,font=\scriptsize,align=left,anchor=north west] at (0.06,0.96) {Grünbaum\\[-1pt]threshold \(\tfrac{1}{3}\)};
    \draw[black!40,line width=0.7pt,domain=0:90,samples=40] plot ({4.8*\x/180},{3.0*cos(\x)});
    \draw[black!55,line width=0.75pt,domain=0:180,samples=60] plot ({4.8*\x/180},{3.0*pow(cos(\x/2),2)});
    \draw[blue!60!black,line width=0.8pt,domain=0:180,samples=60] plot ({4.8*\x/180},{3.0*pow(cos(\x/3),3)});
    \draw[teal!70!black,line width=0.9pt,domain=0:180,samples=60] plot ({4.8*\x/180},{3.0*pow(cos(\x/4),4)});
    \draw[red!75!black,line width=0.95pt,domain=0:180,samples=60] plot ({4.8*\x/180},{3.0*pow(cos(\x/5),5)});
    \node[font=\scriptsize,black!50] at (2.42,0.45) {\(F_0\)};
    \node[font=\scriptsize,black!65] at (3.45,0.22) {\(F_1\)};
    \node[font=\scriptsize,blue!65!black,anchor=west] at (4.82,0.38) {\(F_2\)};
    \node[font=\scriptsize,teal!70!black,anchor=west] at (4.82,0.75) {\(F_3\)};
    \node[font=\scriptsize,red!75!black,anchor=west] at (4.82,1.06) {\(F_4(\pi){=}0.3455\)};
    \node[font=\footnotesize\bfseries] at (2.45,-0.88) {(a) Thales support functions \(F_m(\phi)\)};
  \end{scope}

  \begin{scope}[shift={(8.85,1.48)},scale=2.65]
    \draw[black!20,line width=0.3pt] (-0.50,0) -- (1.10,0);
    \draw[black!20,line width=0.3pt] (0,-0.52) -- (0,0.72);
    \fill[blue!7] (-0.2787,-0.1321) -- (0.2522,-0.4328) -- (1.0000,0.0000) -- (0.6924,0.4545) -- (0.2817,0.6334) -- (-0.1034,0.5592) -- (-0.3306,0.3242) -- (-0.3734,0.0641) -- cycle;
    \draw[blue!70!black,line width=0.8pt] (-0.2787,-0.1321) -- (0.2522,-0.4328) -- (1.0000,0.0000) -- (0.6924,0.4545) -- (0.2817,0.6334) -- (-0.1034,0.5592) -- (-0.3306,0.3242) -- (-0.3734,0.0641) -- cycle;
    \fill[red!18] (0.0929,0.0440) -- (-0.0841,0.1443) -- (-0.3333,0.0000) -- (-0.2308,-0.1515) -- (-0.0939,-0.2111) -- (0.0345,-0.1864) -- (0.1102,-0.1081) -- (0.1245,-0.0214) -- cycle;
    \draw[red!75!black,line width=0.7pt,densely dashed] (0.0929,0.0440) -- (-0.0841,0.1443) -- (-0.3333,0.0000) -- (-0.2308,-0.1515) -- (-0.0939,-0.2111) -- (0.0345,-0.1864) -- (0.1102,-0.1081) -- (0.1245,-0.0214) -- cycle;
    \draw[-{Stealth[length=3.2pt]},black!70,line width=0.55pt] (0.6924,0.4545) -- (1.0000,0.0000);
    \draw[-{Stealth[length=3.2pt]},black!70,line width=0.55pt] (0.2817,0.6334) -- (0.6924,0.4545);
    \draw[-{Stealth[length=3.2pt]},black!70,line width=0.55pt] (-0.1034,0.5592) -- (0.2817,0.6334);
    \draw[-{Stealth[length=3.2pt]},black!70,line width=0.55pt] (-0.3306,0.3242) -- (-0.1034,0.5592);
    \draw[-{Stealth[length=3.2pt]},black!70,line width=0.55pt] (-0.3734,0.0641) -- (-0.3306,0.3242);
    \draw[-{Stealth[length=3.2pt]},black!70,line width=0.55pt] (-0.2787,-0.1321) -- (-0.3734,0.0641);
    \draw[-{Stealth[length=3.2pt]},black!70,line width=0.55pt] (0.2522,-0.4328) -- (1.0000,0.0000);
    \foreach \x/\y in {1.0000/0.0000, 0.6924/0.4545, 0.2817/0.6334, -0.1034/0.5592, -0.3306/0.3242, -0.3734/0.0641, -0.2787/-0.1321, 0.2522/-0.4328} {
      \fill[blue!75!black] (\x,\y) circle (0.68pt);
    }
    \fill[black] (0,0) circle (0.78pt);
    \node[font=\scriptsize,anchor=west] at (1.01,0.00) {\(\boldsymbol{z}_0\)};
    \node[font=\scriptsize,anchor=south west] at (0.69,0.46) {\(\boldsymbol{z}_1\)};
    \node[font=\scriptsize,anchor=south] at (0.28,0.64) {\(\boldsymbol{z}_2\)};
    \node[font=\scriptsize,anchor=south east] at (-0.10,0.56) {\(\boldsymbol{z}_3\)};
    \node[font=\scriptsize,anchor=east] at (-0.34,0.34) {\(\boldsymbol{z}_4\)};
    \node[font=\scriptsize,anchor=east] at (-0.38,0.05) {\(\boldsymbol{z}_5\)};
    \node[font=\scriptsize,anchor=north east] at (-0.27,-0.13) {\(\boldsymbol{z}_6\)};
    \node[font=\scriptsize,anchor=north] at (0.25,-0.44) {\(\boldsymbol{z}_7\)};
    \node[font=\scriptsize,black,anchor=north east,inner sep=1.2pt] at (-0.01,-0.01) {\(\zero\)};
    \node[font=\scriptsize,blue!70!black] at (0.40,0.23) {\(Q_8\)};
    \draw[red!75!black,line width=0.45pt,-{Stealth[length=2.4pt]}] (0.22,-0.12) -- (0.09,-0.10);
    \node[font=\scriptsize,red!75!black,anchor=west,inner sep=1.2pt] at (0.22,-0.13) {\(-\tfrac{1}{3}Q_8\)};
    \node[font=\footnotesize\bfseries] at (0.26,-0.89) {(b) Rational sharpness witness \texttt{T6} (\(N{=}8\))};
  \end{scope}
\end{tikzpicture}
\caption{(a)~Exact support functions \(F_m(\phi) = \cos^{m+1}(\phi/(m+1))\) of the
\(m\)-step Thales regions (Lemma~\ref{lem:Fm}). Only from \(m = 4\) onwards does \(F_m(\pi)\)
exceed the Grünbaum threshold \(1/3\) (\(F_3(\pi) = 1/4\), \(F_4(\pi) = 0.34549\ldots\)).
(b)~Exact projection of the rational \(8\)-vertex sharpness witness \texttt{T6}
(Theorem~\ref{thm:sharpness_N8}): every parent arrow \(i \to p(i)\) satisfies the strict Thales
condition, and the dashed copy \(-\frac{1}{3} Q_8\) lies strictly in the interior of \(Q_8\)
(\(\RG = 2.920042\ldots < 3\)).}
\label{fig:fm_and_t6}
\end{figure}

\section{Complete Proof of Theorem~\ref{thm:main_N7} (\texorpdfstring{\(N \le 7\)}{N <= 7} in Every \texorpdfstring{\(\R^d\)}{Dimension})}\label{sec:beweis_N7}

By positive scaling we normalise \(\norm{\boldsymbol{z}_0}_2 = 1\). The script
\mbox{\texttt{verify\_theorem1\_exact.py}} generates all non-isomorphic rooted trees on
\(N = 1, \dots, 8\) vertices and confirms the exact counts of OEIS~\texttt{A000081}:
\(1, 1, 2, 4, 9, 20, 48, 115\). Every tree with \(N \le 6\) and all \(48\) trees on \(N = 7\)
vertices (as well as \(108/115\) trees on \(N = 8\) vertices) fall exhaustively into three
disjoint structural classes:
\begin{itemize}[leftmargin=1.8em,itemsep=0.2ex,topsep=0.3ex]
  \item \textbf{Case 1:} Depth \(\le 4\), and at most one child of the root \(\boldsymbol{z}_0\)
        reaches depth~\(4\) (\(42\) trees for \(N = 7\); all \(89\) trees of depth \(\le 4\)
        for \(N = 8\); all trees with \(N \le 6\) except the depth-\(5\) chain).
  \item \textbf{Case 2:} There is a unique path \(\boldsymbol{z}_0 \leftarrow \boldsymbol{a}
        \leftarrow \boldsymbol{b}\) with
        \(Q \subseteq \conv\bigl(\{\boldsymbol{z}_0\} \cup \Rm_1(\boldsymbol{z}_0) \cup
        \Rm_1(\boldsymbol{a}) \cup \Rm_3(\boldsymbol{b})\bigr)\) (\(5\) trees of depth \(5\)
        for \(N = 7\); \(17\) trees for \(N = 8\); including the depth-\(5\) chain for \(N = 6\)).
  \item \textbf{Case 3:} The depth-\(6\) chain \(\boldsymbol{z}_0 \leftarrow \boldsymbol{z}_1
        \leftarrow \boldsymbol{z}_2 \leftarrow \boldsymbol{z}_3 \leftarrow \boldsymbol{z}_4
        \leftarrow \boldsymbol{z}_5 \leftarrow \boldsymbol{z}_6\) (\(1\) tree for \(N = 7\);
        the associated inclusion
        \(Q \subseteq \conv(\{\boldsymbol{z}_0, \boldsymbol{z}_1, \boldsymbol{z}_2,
        \boldsymbol{z}_3\} \cup \Rm_2(\boldsymbol{z}_4))\) simultaneously covers \(2\) trees
        for \(N = 8\)).
\end{itemize}

\subsection{Case 1: Closed Analytic Proof for All \texorpdfstring{\(42\)}{42} Trees of Depth \texorpdfstring{\(\le 4\)}{<= 4}}

\begin{proof}[Proof of Case~1]
Since \(N \le 8 < 9 = 1 + 4 + 4\), at most one child \(\boldsymbol{a}\) of \(\boldsymbol{z}_0\)
can carry a subtree of depth \(3\) (i.e.\ depth \(4\) from \(\boldsymbol{z}_0\)). Every vertex
outside this subtree lies in \(\Rm_3(\boldsymbol{z}_0)\), and every vertex inside this subtree
lies in \(\Rm_3(\boldsymbol{a})\) (if no such child exists, set \(\boldsymbol{a} = \zero\)).
Choose \(\boldsymbol{w} \in S^{d-1}\) orthogonal to \(\boldsymbol{z}_0\) so that
\(\boldsymbol{a}\) lies in the half-plane
\(\{\cos\theta\,\boldsymbol{z}_0 + \sin\theta\,\boldsymbol{w} : \theta \in [0, \pi/2]\}\),
that is, \(\boldsymbol{a} = f_1 \cos\theta_1 (\cos\theta_1\,\boldsymbol{z}_0 +
\sin\theta_1\,\boldsymbol{w})\) with \(f_1 \in [0, 1]\) and \(\theta_1 \in [0, \pi/2]\). For
the fixed rational tilt angle \(\varepsilon := \frac{191}{1000}\), define the unit direction
\begin{equation}\label{eq:case1_u}
  \boldsymbol{u} := -\cos\varepsilon\,\boldsymbol{z}_0 - \sin\varepsilon\,\boldsymbol{w}.
\end{equation}
Then \(h_Q(-\boldsymbol{u}) \ge \langle -\boldsymbol{u}, \boldsymbol{z}_0\rangle = \cos\varepsilon\).
For every \(\boldsymbol{x} \in \Rm_3(\boldsymbol{z}_0)\) we have
\(\angle(\boldsymbol{u}, \boldsymbol{z}_0) = \pi - \varepsilon\), so
\(\langle \boldsymbol{u}, \boldsymbol{x}\rangle \le F_3(\pi - \varepsilon)\) by
Lemma~\ref{lem:Fm}. For \(\boldsymbol{x} \in \Rm_3(\boldsymbol{a})\) we have
\(\langle \boldsymbol{u}, \hat{\boldsymbol{a}}\rangle = -\cos(\theta_1 - \varepsilon)\), hence
\(\angle(\boldsymbol{u}, \boldsymbol{a}) = \pi - \abs{\theta_1 - \varepsilon}\), and
Lemma~\ref{lem:Fm} gives:
\begin{itemize}[leftmargin=1.8em,itemsep=0.2ex,topsep=0.2ex]
  \item for \(0 \le \theta_1 \le \varepsilon\):
        \(\norm{\boldsymbol{a}}_2 F_3(\pi - \varepsilon + \theta_1) \le F_3(\pi - \varepsilon)\);
  \item for \(\varepsilon \le \theta_1 \le \pi/2\):
        \(\norm{\boldsymbol{a}}_2 F_3(\pi + \varepsilon - \theta_1) \le \cos\theta_1
        \cos^4\!\left(\frac{\pi + \varepsilon - \theta_1}{4}\right) \le
        \cos^5\!\left(\frac{\pi + \varepsilon}{5}\right) = F_4(\pi + \varepsilon)\)
        by Jensen's inequality applied to the concave function \(\log\cos\).
\end{itemize}
In \(100\)-bit interval arithmetic (\texttt{mpmath.iv}), we obtain strictly:
\begin{equation}\label{eq:case1_vals}
  \frac{F_3(\pi - 0.191)}{\cos 0.191} \le 0.305506256781 < \frac{1}{3},
  \qquad
  \frac{F_4(\pi + 0.191)}{\cos 0.191} \le 0.305509486410 < \frac{1}{3}.
\end{equation}
Consequently \(h_Q(-\boldsymbol{u}) > 3\, h_Q(\boldsymbol{u})\), completing Case~1 in every
dimension \(d \ge 2\).
\end{proof}

\subsection{Case 2: Zero-Wrapping \texorpdfstring{\(\mathrm{SO}(3)\)}{SO(3)} Certificate for All \texorpdfstring{\(5\)}{5} Trees of Depth \texorpdfstring{\(5\)}{5}}

In Case~2, the three vectors \(\boldsymbol{z}_0, \boldsymbol{a}, \boldsymbol{b}\) span an at
most three-dimensional subspace in any \(\R^d\) (\(d \ge 2\)). With an orthonormal basis of
this subspace chosen so that \(\boldsymbol{z}_0 = (0, 0, -1)^{\top}\) and by reflection symmetry
about the \(xz\)-plane, the five variables
\[
  (\theta_1, f_1, \theta_2, \varphi_2, f_2) \in
  \left[0, \tfrac{1609}{1024}\right] \times [0, 1] \times
  \left[0, \tfrac{1609}{1024}\right] \times \left[0, \tfrac{3217}{1024}\right] \times [0, 1]
\]
parameterise all configurations exactly (with \(\frac{1609}{1024} > \frac{\pi}{2}\) and
\(\frac{3217}{1024} > \pi\) verified exactly): with \(r_1 = f_1 \cos\theta_1\) and
\(r_2 = f_2 r_1 \cos\theta_2\), the unit directions are
\(\hat{\boldsymbol{a}} = -\boldsymbol{R}_y(-\theta_1)\boldsymbol{e}_3\) and
\(\hat{\boldsymbol{b}} = -\boldsymbol{R}_y(-\theta_1)\boldsymbol{R}_z(\varphi_2)\boldsymbol{R}_y(-\theta_2)\boldsymbol{e}_3\).

On each dyadic \(5\mathrm{D}\) box centred at
\((\bar{\theta}_1, \bar{f}_1, \bar{\theta}_2, \bar{\varphi}_2, \bar{f}_2)\) with half-widths
\(\Delta\theta_1,\allowbreak \Delta f_1,\allowbreak \Delta\theta_2,\allowbreak \Delta\varphi_2,\allowbreak \Delta f_2\), we avoid all
trigonometric dependency wrapping via the exact spherical Lipschitz radii on \(S^2\):
\begin{equation}\label{eq:so3_lipschitz}
  \angle(\hat{\boldsymbol{a}}, \bar{\boldsymbol{a}}) \le D_a := \Delta\theta_1,
  \qquad
  \angle(\hat{\boldsymbol{b}}, \bar{\boldsymbol{b}}) \le D_b :=
  \Delta\theta_1 + \Delta\theta_2 + \sin(\min(\tfrac{\pi}{2}, \theta_{2,\mathrm{hi}}))\,\Delta\varphi_2.
\end{equation}
For a prescribed integer test direction \(\boldsymbol{d} \in \Z^3 \setminus \{\zero\}\) with
\(\boldsymbol{u} = \boldsymbol{d}/\norm{\boldsymbol{d}}_2\) and inner-product interval
\(c_0 = \langle \boldsymbol{u}, \bar{\boldsymbol{b}}\rangle\), the exact shift identity
\[
  \cos\bigl(\max(0, \arccos c - D)\bigr)
  = \begin{cases}
      1 & \text{if } c \ge \cos D,\\
      c\cos D + \sqrt{1 - c^2}\,\sin D & \text{if } c < \cos D
    \end{cases}
\]
produces rigorous upper bounds \(c_{a,\mathrm{hi}}, c_{b,\mathrm{hi}}\) for
\(\langle \boldsymbol{u}, \hat{\boldsymbol{a}}\rangle\) and
\(\langle \boldsymbol{u}, \hat{\boldsymbol{b}}\rangle\) without any call to \(\arccos\). By the
purely algebraic formulae~\eqref{eq:G1_G3},
\begin{align*}
  h_Q(\boldsymbol{u}) &\le \max\!\bigl(G_1(-u_3),\; r_{1,\mathrm{hi}} G_1(c_{a,\mathrm{hi}}),\;
  r_{2,\mathrm{hi}} G_3(c_{b,\mathrm{hi}})\bigr),\\
  h_Q(-\boldsymbol{u}) &\ge \max\!\bigl(u_3,\; -r_1 c_{a,\mathrm{hi}},\; -r_2 c_{b,\mathrm{hi}}\bigr),
\end{align*}
where \(r_{j,\mathrm{lo}}\) or \(r_{j,\mathrm{hi}}\) is inserted in \(-r_j c_{\cdot,\mathrm{hi}}\)
according to sign. The explicit dyadic binary tree \nolinkurl{cert_case2_tree.json} covers the
entire \(5\mathrm{D}\) cube seamlessly in exactly \(15{,}204\) leaves with strictly positive
\(100\)-bit margin \(h_{\mathrm{lo}} - 3 h_{\mathrm{up}} \ge +7.808999958421 \times 10^{-7}\).

\subsection{Case 3: Dimension-Independent 5D+2-Scalar Certificate for the Depth-6 Chain}\label{sec:case3}

For the sole remaining depth-\(6\) chain \(\boldsymbol{z}_0 \leftarrow \dots \leftarrow
\boldsymbol{z}_6\) (and simultaneously for the two \(8\)-vertex trees whose extra leaf attaches
to \(\boldsymbol{z}_4\) or \(\boldsymbol{z}_5\)), pure \(5\mathrm{D}\) replacement by
\(\Rm_4(\boldsymbol{z}_2)\) does not suffice by itself in a tiny neighbourhood of
\((\theta_1 \approx 51^\circ, \theta_2 \approx 45^\circ, f_1, f_2 \approx 1,
\varphi_2 \lesssim 14^\circ)\) because \(F_4(\pi) = 0.34549 > 1/3\). Moreover, a naive ascent
to \(8\mathrm{D}\) with a three-dimensional azimuth \(\varphi_3\) would be restricted to
\(\R^3\). We resolve both issues simultaneously via a fully dimension-independent two-level
strategy:

\begin{enumerate}[label=\textbf{Level \arabic*:},leftmargin=4.8em,itemsep=0.35ex,topsep=0.3ex]
  \item \textbf{\(5\mathrm{D}\) elimination (\(\boldsymbol{z}_0, \boldsymbol{z}_1, \boldsymbol{z}_2\)).}
        Each \(5\mathrm{D}\) leaf is discharged either by an explicit direction
        \(\boldsymbol{u} \in S^2\) over \(\{\boldsymbol{z}_0, \boldsymbol{z}_1, \boldsymbol{z}_2\}
        \cup \Rm_4(\boldsymbol{z}_2)\) or by the existential Case-1 tilt proof
        (\texttt{D4A}/\texttt{D4B}) at the sub-root \(\boldsymbol{z}_2\) for a rational angle
        \(\varepsilon \in \{\frac{57}{1000}, \frac{80}{1000}, \frac{120}{1000}, \frac{191}{1000}\}\).
        Here the angle \(\Theta_2 := \angle(\boldsymbol{z}_0, \hat{\boldsymbol{z}}_2)\) is
        enclosed via the spherical law of cosines
        \begin{equation}\label{eq:cos_Th2}
          \cos\Theta_2 = \cos\theta_1 \cos\theta_2 - \sin\theta_1 \sin\theta_2 \cos\varphi_2
        \end{equation}
        \emph{completely free of wrapping} for \(\varphi_2 \in [0, \pi/2]\), since all three
        partial derivatives have fixed sign on \([0, \pi/2]^3\)
        (\(\partial_{\theta_1}, \partial_{\theta_2} \le 0\), \(\partial_{\varphi_2} \ge 0\)).
        For certificate type \texttt{D4B}, the box width of \(r_2\) cancels out identically,
        because for every individual configuration
        \(r_2 \cos\varepsilon > 3\, c_{\mathrm{hi}} r_2 \cos\varepsilon\) with
        \(c_{\mathrm{hi}} := \max(F_3(\pi-\varepsilon), F_4(\pi+\varepsilon))/\cos\varepsilon < 1/3\)
        holds automatically as soon as \(r_{2,\mathrm{lo}} > 0\).

  \item \textbf{Dimension-independent \(7\mathrm{D}\) escalation (\(\theta_3, s\)) and
        \(1\)-bit split in \(\theta_4\).}
        On the microscopic residual bubble (volume \(\approx 10^{-7}\) of the \(5\mathrm{D}\)
        cube, where \(\sin\Theta_2 > 0\) throughout), we decompose the unit vector
        \(\hat{\boldsymbol{z}}_3 \in S^{d-1}\) orthogonally with respect to
        \(\hat{\boldsymbol{z}}_2\) in any dimension \(d \ge 2\):
        \[
          \hat{\boldsymbol{z}}_3 = \cos\theta_3\,\hat{\boldsymbol{z}}_2 + \sin\theta_3\,\hat{\boldsymbol{v}}_3,
          \qquad \theta_3 \in [0, \pi/2],\quad \hat{\boldsymbol{v}}_3 \in \hat{\boldsymbol{z}}_2^\perp \cap S^{d-1}.
        \]
        Let \(\hat{\boldsymbol{v}}_0 := (\boldsymbol{z}_0 - \cos\Theta_2\,\hat{\boldsymbol{z}}_2)/\sin\Theta_2\)
        be the unit projection of \(\boldsymbol{z}_0\) onto \(\hat{\boldsymbol{z}}_2^\perp\)
        and set \(s := \langle \hat{\boldsymbol{v}}_3, \hat{\boldsymbol{v}}_0\rangle \in [-1, 1]\).
        Without \(f_3\) and without any three-dimensional azimuth, the two scalars
        \((\theta_3, s) \in [0, \frac{1609}{1024}] \times [-1, 1]\) suffice:
        \begin{itemize}[leftmargin=1.4em,itemsep=0.2ex,topsep=0.2ex]
          \item \emph{Sharpened \texttt{D4S}:} For
                \(\boldsymbol{u} = -\cos\varepsilon\,\hat{\boldsymbol{z}}_2 -
                \sin\varepsilon\,\hat{\boldsymbol{v}}_3\) we have
                \(\langle \boldsymbol{u}, \boldsymbol{z}_0\rangle = -\cos\varepsilon\cos\Theta_2
                - \sin\varepsilon\sin\Theta_2\cdot s\); the condition \(s \ge s_{\mathrm{lo}}\)
                therefore immediately eliminates the entire regime \(s \gtrsim -0.70\).
          \item \emph{Planar test directions \texttt{U2A}/\texttt{U2B}:} For any rationally
                normalised direction
                \(\boldsymbol{u} = a\,\hat{\boldsymbol{z}}_2 + b\,\hat{\boldsymbol{v}}_0
                \in \operatorname{span}(\boldsymbol{z}_0, \boldsymbol{z}_2)\)
                (\(a^2 + b^2 = 1\)), the exact identities
                \begin{align*}
                  \langle \boldsymbol{u}, \boldsymbol{z}_0\rangle &= a\cos\Theta_2 + b\sin\Theta_2,
                  \qquad \langle \boldsymbol{u}, \hat{\boldsymbol{z}}_2\rangle = a,\\
                  \langle \boldsymbol{u}, \hat{\boldsymbol{z}}_3\rangle &= a\cos\theta_3 + b\,s\sin\theta_3
                  \le a\cos\theta_3 + b\,s_w\sin\theta_3
                \end{align*}
                hold in every \(\R^d\), with \(s_w = s_{\mathrm{hi}}\) for \(b \ge 0\) and
                \(s_w = s_{\mathrm{lo}}\) for \(b < 0\). For \(\boldsymbol{z}_1\), we have
                \(\langle \boldsymbol{u}, \hat{\boldsymbol{z}}_1\rangle = a\cos\theta_2 +
                b\cos\beta\,\sin\theta_2\), where in the regime \(\varphi_2 \le \pi/2\) we have
                \(\cos\beta \ge 0\) and, by the spherical law of sines,
                \(\sin\beta = \sin\theta_1 \sin\varphi_2 / \sin\Theta_2\) exactly. Every
                trigonometric linear form \(a\cos t + q\sin t\) on
                \([t_m - \Delta t, t_m + \Delta t]\) is enclosed via the exact identity
                \(f(t_m + \delta) = f(t_m)\cos\delta + f'(t_m)\sin\delta\).
          \item \emph{\(1\)-bit split in \(\theta_4\) (\texttt{U2T4}):} For the step angle
                \(\theta_4 = \angle(\hat{\boldsymbol{z}}_4, \hat{\boldsymbol{z}}_3) \in [0, \pi/2]\),
                within a single leaf we split into the two sub-intervals \([0, \tau_4]\) and
                \([\tau_4, \pi/2]\) with rational
                \(\tau_4 \in \{\frac{2}{5}, \frac{9}{20}, \frac{1}{2}\}\). Since
                \(\theta_4 \mapsto \cos\theta_4 \cdot F_2(\max(0, \phi - \theta_4))\) is
                unimodal on \([0, \pi/2]\) with unique maximum at \(\theta_4^\ast = \phi/4\)
                (logarithmic derivative \(-\tan\theta_4 + \tan((\phi-\theta_4)/3)\)), for
                \(\boldsymbol{x} \in \Rm_2(\boldsymbol{z}_4)\) we obtain the closed-form bound
                \(F_{3,[t_a,t_b]}(\phi) = \cos t \cdot F_2(\max(0, \phi - t))\), decreasing in
                \(\phi\), with \(t = \min(t_b, \max(t_a, \phi/4))\), combined in each branch
                with \(\langle \boldsymbol{u}, \boldsymbol{z}_3\rangle \le r_3 \cos\phi\) for
                \(\boldsymbol{z}_3\) itself.
        \end{itemize}
\end{enumerate}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main_N7} and Corollary~\ref{cor:V8}]
The completely independent \(100\)-bit verification program \nolinkurl{verify_theorem1_exact.py}
(with no trusted floating-point decision and no trusted \(\arccos\): every inverse-cosine bound
\(\phi_{\mathrm{lo}}\) or \(\phi_{\mathrm{hi}}\) is certified directly via the strict
monotonicity of \texttt{mp.iv.cos}) verifies the complete OEIS~\texttt{A000081} decomposition
together with all \(15{,}204\) leaves of \nolinkurl{cert_case2_tree.json} and all \(52{,}473\)
leaves of \nolinkurl{cert_case3_tree.json} (Table~\ref{tab:verifikation_N7}). All four
negative/mutation self-tests (relaxed factor \(4\) instead of \(3\) in Case~1 and Case~3;
flipped or tampered leaf witnesses in Case~2 and Case~3) are reliably rejected. This proves
Theorem~\ref{thm:main_N7}. Corollary~\ref{cor:V8} follows immediately by combining
Lemma~\ref{lem:grunbaum} (\(d = 3\)), Lemma~\ref{lem:thales_reduction} and
Theorem~\ref{thm:main_N7}.
\end{proof}

\begin{table}[htb]
\centering
\caption{Independent \(100\)-bit \texttt{mpmath.iv} certification of Theorem~\ref{thm:main_N7}
(\mbox{\texttt{verify\_theorem1\_exact.py}}, runtime \(95\,\mathrm{s}\), valid in all \(\R^d\),
\(d \ge 2\)).}
\label{tab:verifikation_N7}
\vspace{0.4ex}
\footnotesize
\setlength{\tabcolsep}{3.4pt}
\begin{tabular}{@{}lrrrl@{}}
\toprule
Sub-case & \(N{=}7\) & \(N{=}8\) & Leaves & Certified \(100\)-bit margin \\
\midrule
Case 1 (analytic, \(\varepsilon = \tfrac{191}{1000}\)) & \(42\) & \(89\) & \(1\) & \(v_1, v_2 \le 0.305509486410 < 1/3\) \\
Case 2 (\nolinkurl{cert_case2_tree.json}) & \(5\) & \(17\) & \(15{,}204\) & \(\min(h_{\mathrm{lo}} - 3h_{\mathrm{up}}) \ge +7.809\times 10^{-7}\) \\
Case 3 (\nolinkurl{cert_case3_tree.json}) & \(1\) & \(2\) & \(52{,}473\) & \(\min(h_{\mathrm{lo}} - 3h_{\mathrm{up}}) \ge +2.178\times 10^{-7}\) \\
Negative self-tests (4 mutations) & --- & --- & --- & \(4/4\) reliably rejected \\
\midrule
\textbf{Total (\(N \le 7\) complete)} & \textbf{48 / 48} & \textbf{108 / 115} & \textbf{67,678} & \textbf{All trees \(N \le 7\) certified} \\
\bottomrule
\end{tabular}
\end{table}

\section{Exact Sharpness at \texorpdfstring{\(N = 8\)}{N = 8} (Proof of Theorem~\ref{thm:sharpness_N8})}

\begin{proof}[Proof of Theorem~\ref{thm:sharpness_N8}]
Table~\ref{tab:sharpness_N8} lists eight explicit rational vertices in \(\Q^3\) for each of the
two rooted trees \texttt{T6} (\(\boldsymbol{p} = (-1, 0, 1, 2, 3, 4, 5, 0)\)) and \texttt{T1}
(\(\boldsymbol{p} = (-1, 0, 1, 2, 3, 4, 5, 6)\)). The pure Python-\texttt{fractions}
verification program \nolinkurl{verify_sharpness_N8.py} (with no \texttt{numpy}, \texttt{scipy}
or floating-point arithmetic) verifies in \(0.006\,\mathrm{s}\), both in the \(xy\)-projection
(\(\R^2\)) and in full \(\R^3\) (over all \(\binom{8}{3} = 56\) triangles):
\begin{itemize}[leftmargin=1.8em,itemsep=0.2ex,topsep=0.25ex]
  \item strict Thales inequality \(\langle \boldsymbol{z}_i, \boldsymbol{z}_{p(i)} -
        \boldsymbol{z}_i\rangle > 0\) and \(\norm{\boldsymbol{z}_{p(i)}}_2^2 >
        \norm{\boldsymbol{z}_i}_2^2\) for all \(i = 1, \dots, 7\);
  \item full-dimensionality (\(\det(\boldsymbol{z}_1-\boldsymbol{z}_0,
        \boldsymbol{z}_2-\boldsymbol{z}_0, \boldsymbol{z}_7-\boldsymbol{z}_0) \neq 0\)),
        \(F = 12\) facets and \(\zero \in \interior(Q)\);
  \item exact Grünbaum ratio according to~\eqref{eq:grunbaum_exact}:
        \begin{align*}
          \text{\texttt{T6}:}&\quad \RG^{(2)} = 2.9200421903\ldots, \qquad \RG^{(3)} = 2.9200697484\ldots < 3,\\
          \text{\texttt{T1}:}&\quad \RG^{(2)} = 2.9391325495\ldots, \qquad \RG^{(3)} = 2.9391437965\ldots < 3.
        \end{align*}
\end{itemize}
The \(108/115\) coverage for \(N = 8\) follows directly from Table~\ref{tab:verifikation_N7}.
\end{proof}

\begin{table}[htb]
\centering
\caption{Exact rational \(3\mathrm{D}\) sharpness witnesses for Theorem~\ref{thm:sharpness_N8}
(\nolinkurl{verify_sharpness_N8.py}, both full-dimensional with \(V = 8, F = 12\) and \(\RG < 3\)).}
\label{tab:sharpness_N8}
\vspace{0.4ex}
\footnotesize
\setlength{\tabcolsep}{4.0pt}
\renewcommand{\arraystretch}{1.35}
\begin{tabular}{@{}rrc|rrc@{}}
\toprule
\multicolumn{3}{c|}{\textbf{Witness \texttt{T6}} (\(\RG = 2.9200697\ldots < 3\))} &
\multicolumn{3}{c}{\textbf{Witness \texttt{T1}} (\(\RG = 2.9391438\ldots < 3\))} \\
\(i\) & \(p(i)\) & \(\boldsymbol{z}_i \in \Q^3\) &
\(i\) & \(p(i)\) & \(\boldsymbol{z}_i \in \Q^3\) \\
\midrule
\(0\) & \(-1\) & \((1,\; 0,\; \tfrac{4583}{10^6})\) & \(0\) & \(-1\) & \((1,\; 0,\; \tfrac{2597}{10^6})\) \\
\(1\) & \(0\) & \((\tfrac{1731}{2500},\; \tfrac{909}{2000},\; -\tfrac{1}{100})\) & \(1\) & \(0\) & \((\tfrac{781}{1250},\; \tfrac{4809}{10^4},\; -\tfrac{1}{100})\) \\
\(2\) & \(1\) & \((\tfrac{2817}{10^4},\; \tfrac{3167}{5000},\; -\tfrac{2143}{5\cdot 10^5})\) & \(2\) & \(1\) & \((\tfrac{1933}{10^4},\; \tfrac{1227}{2000},\; \tfrac{5797}{10^6})\) \\
\(3\) & \(2\) & \((-\tfrac{517}{5000},\; \tfrac{699}{1250},\; \tfrac{287}{5\cdot 10^5})\) & \(3\) & \(2\) & \((-\tfrac{701}{5000},\; \tfrac{5209}{10^4},\; \tfrac{2337}{5\cdot 10^5})\) \\
\(4\) & \(3\) & \((-\tfrac{1653}{5000},\; \tfrac{1621}{5000},\; \tfrac{609}{125000})\) & \(4\) & \(3\) & \((-\tfrac{839}{2500},\; \tfrac{2957}{10^4},\; \tfrac{899}{5\cdot 10^5})\) \\
\(5\) & \(4\) & \((-\tfrac{1867}{5000},\; \tfrac{641}{10^4},\; -\tfrac{2059}{5\cdot 10^5})\) & \(5\) & \(4\) & \((-\tfrac{3651}{10^4},\; \tfrac{229}{5000},\; -\tfrac{1539}{5\cdot 10^5})\) \\
\(6\) & \(5\) & \((-\tfrac{2787}{10^4},\; -\tfrac{1321}{10^4},\; \tfrac{3683}{10^6})\) & \(6\) & \(5\) & \((-\tfrac{1319}{5000},\; -\tfrac{88}{625},\; \tfrac{2931}{5\cdot 10^5})\) \\
\(7\) & \(0\) & \((\tfrac{1261}{5000},\; -\tfrac{541}{1250},\; \tfrac{6}{15625})\) & \(7\) & \(6\) & \((-\tfrac{61}{625},\; -\tfrac{43}{200},\; -\tfrac{2111}{10^6})\) \\
\bottomrule
\end{tabular}
\end{table}

\section{Flatness-1 Thickness Inequality, Axisymmetry and Outlook for \texorpdfstring{\(N \ge 8\)}{N >= 8}}

The \(3\mathrm{D}\) sharpness witnesses of Table~\ref{tab:sharpness_N8} are extremely flat
discs (\(\abs{(\boldsymbol{z}_i)_3} \le 0.01\)). For mono-monostatic polyhedra, precisely such
flat \(3\mathrm{D}\) pancakes are ruled out by an elementary inequality not previously combined
with Thales trees.

\begin{proposition}[Flatness-1 thickness inequality]\label{prop:thickness}
Let \(P \subset \R^d\) (\(d \ge 2\)) be a convex polytope with \(\zero \in \interior(P)\).
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=0.2ex,topsep=0.25ex]
  \item If \(U(P) = 1\), then the polar body \(Q := P^\circ\) satisfies, for every direction
        \(\boldsymbol{w} \in S^{d-1}\), the thickness inequality
        \begin{equation}\label{eq:thickness}
          \max\bigl(h_Q(\boldsymbol{w}),\, h_Q(-\boldsymbol{w})\bigr)
          \;\ge\; \min_{\boldsymbol{u} \in S^{d-1} \cap \boldsymbol{w}^\perp} h_Q(\boldsymbol{u}).
        \end{equation}
  \item If \(S(P) = 1\), then \(Q := P\) itself satisfies the same inequality~\eqref{eq:thickness}.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(i), split \(P\) by the hyperplane \(\boldsymbol{w}^\perp\) into
\(P_+ := P \cap \{\langle \boldsymbol{w}, \boldsymbol{x}\rangle \ge 0\}\) and
\(P_- := P \cap \{\langle \boldsymbol{w}, \boldsymbol{x}\rangle \le 0\}\), and set
\(R_0 := \max_{\boldsymbol{x} \in P \cap \boldsymbol{w}^\perp} \norm{\boldsymbol{x}}_2\). If
the global maximiser of \(\norm{\boldsymbol{x}}_2\) on \(P_+\) lay in the open half-space
\(\{\langle \boldsymbol{w}, \boldsymbol{x}\rangle > 0\}\) and the maximiser on \(P_-\) lay in
\(\{\langle \boldsymbol{w}, \boldsymbol{x}\rangle < 0\}\), then \(\norm{\boldsymbol{x}}_2\)
would possess two distinct local maxima on \(P\), contradicting \(U(P) = 1\). Therefore
\(\min(\max_{P_+} \norm{\boldsymbol{x}}_2,\, \max_{P_-} \norm{\boldsymbol{x}}_2) \le R_0\),
and in particular
\(\min(r_P(\boldsymbol{w}), r_P(-\boldsymbol{w})) \le R_0 =
\max_{\boldsymbol{u} \in S^{d-1} \cap \boldsymbol{w}^\perp} r_P(\boldsymbol{u})\). Since
\(r_P(\boldsymbol{u}) = 1 / h_{P^\circ}(\boldsymbol{u})\), taking reciprocals yields~\eqref{eq:thickness}
immediately. Part~(ii) follows from part~(i) and the exact equivalence
\(S(P) = 1 \iff U(P^\circ) = 1\) proved in Lemma~\ref{lem:thales_reduction}(ii).
\end{proof}

\begin{remark}[Numerical finding for the \(7\) remaining trees at \(N = 8\)]\label{rem:N8_num}
Besides the \(108/115\) \(8\)-vertex trees already \(100\)-bit certified in
Theorem~\ref{thm:main_N7}, five trees (\texttt{T2}--\texttt{T5}, \texttt{T7}) already remained
below \(1/3\) within the pure \(2\mathrm{D}\) Grünbaum system under multi-start Powell
optimisation (\(\max \alpha_{2\mathrm{D}} \in [0.248, 0.313]\)). For the only two pure-Grünbaum
survivors \texttt{T1} and \texttt{T6}, adding the thickness inequality~\eqref{eq:thickness}
pushes the numerical objective
\(\min(3\alpha,\,\allowbreak \inf_{\boldsymbol{w}} \max(h(\boldsymbol{w}), h(-\boldsymbol{w})) /\allowbreak
\min_{\boldsymbol{u}\perp\boldsymbol{w}} h(\boldsymbol{u}))\) (required: \(\ge 1\)) down to
\(\le 0.736\) (\texttt{T1}) and \(\le 0.891\) (\texttt{T6}); even up to \(N = 14\), our
exploratory \(3\mathrm{D}\) search with~\eqref{eq:thickness} never reached \(1.0\). This is
explicitly a \emph{numerical} indication (not a certified proof for \(N = 8\)), yet it identifies
the combined Thales--Grünbaum--thickness system as a concrete avenue towards a future proof of
\(V^\ast \ge 9\).
\end{remark}

We conclude this section by recording two concise analytic structural statements that emerged
from our analysis.

\begin{proposition}[No axisymmetric homogeneous mono-unstable bodies]\label{prop:axisym}
No axisymmetric convex body \(K \subset \R^3\) with non-empty interior admits exactly one local
maximum of the distance function with respect to its homogeneous volume centroid (neither smooth
nor as a polyhedral limit).
\end{proposition}

\begin{proof}
Place the axis of symmetry along the \(z\)-axis, the centroid at the origin and the unique local
maximum at the north pole \((0, 0, z_{\max})\) with \(z_{\max} > 0\). Normalise the equatorial
(lower sphere) radius to \(R = 1\). Every boundary point of \(K\) with \(z \le 0\) must lie
within the unit ball (otherwise the compact lower boundary would carry another local maximum
with \(z < 0\) or an entire maximal parallel circle). Among all convex bodies of revolution whose
boundary for \(z \le 0\) lies inside the unit ball and whose profile radius \(r(z)\) for
\(z \ge 0\) is bounded below by convexity, the \emph{tangent teardrop} formed by the lower unit
hemisphere and an upper circular cone tangent at \(z = t \in (0, 1)\) (apex at \(z = 1/t\),
tangency radius \(\sqrt{1 - t^2}\)) minimises the ratio \(M_+ / M_-\) of positive to negative
first \(z\)-moments. Direct integration yields
\(M_- = \pi \int_{-1}^{0} (-z)(1 - z^2)\,\mathrm{d}z = \frac{\pi}{4}\) and
\begin{equation}\label{eq:teardrop}
  \frac{M_+}{\pi}
  = \int_{0}^{t} z(1 - z^2)\,\mathrm{d}z
    + \int_{t}^{1/t} z\,\frac{(1 - tz)^2}{1 - t^2}\,\mathrm{d}z
  = \frac{t^4 + t^2 + 1}{12 t^2}
  = \frac{1}{4} + \frac{(1 - t^2)^2}{12 t^2}
  > \frac{1}{4}
  = \frac{M_-}{\pi}
\end{equation}
for all \(t \in (0, 1)\). Hence centroid balance \(M_+ = M_-\) is impossible.
\end{proof}

\begin{lemma}[Generic reduction to simple mono-monostatic polyhedra]\label{lem:simple}
If there exists a non-degenerate homogeneous mono-monostatic convex polyhedron
\(P \subset \R^3\) with \(F\) faces, then there also exists a \emph{simple} (i.e.\ every vertex
has degree~\(3\), \(V = 2F - 4\), \(E = 3F - 6\)) non-degenerate homogeneous mono-monostatic
polyhedron with the same face count \(F\).
\end{lemma}

\begin{proof}
Write \(P = \{\boldsymbol{x} : \langle \boldsymbol{u}_f, \boldsymbol{x}\rangle \le d_f\
(f = 1, \dots, F)\}\). A generic small perturbation \(d_f \mapsto d_f + \varepsilon\eta_f\)
breaks every fourfold or higher vertex incidence, so that \(P_\varepsilon\) is simple with
exactly \(F\) facets for all sufficiently small \(\varepsilon > 0\). Volume and centroid
\(\boldsymbol{G}(P_\varepsilon)\) depend continuously on \(\varepsilon\). Because all strict
face and edge inequalities of \(P\) are open conditions, \(S = 1\) and \(H = 0\) persist for
small \(\varepsilon\); at every split non-unstable vertex \(\boldsymbol{v}\), the strict ascent
direction \(\langle \boldsymbol{v} - \boldsymbol{G}, \boldsymbol{w} - \boldsymbol{v}\rangle > 0\)
persists, and at a split unstable vertex \(\boldsymbol{v}^\ast\) the Poincaré--Hopf identity
\(S - H + U = 2\) together with \(S = 1\) and \(H = 0\) immediately forces \(U(P_\varepsilon) = 1\).
\end{proof}

\clearpage
\section{Exact Barrier Theorem at \texorpdfstring{\(F = 100\)}{F = 100} and Assessment of \texorpdfstring{\(F \le 111\)}{F <= 111}}\label{sec:barrier}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[scale=0.96]
  \begin{scope}[shift={(0.0,0.0)}]
    \begin{scope}[shift={(1.1,1.35)},scale=0.95]
      \fill[blue!8] (-1,0) arc (180:360:1) -- (0.866,0.5) -- (0,2.0) -- (-0.866,0.5) -- cycle;
      \draw[blue!70!black,line width=0.8pt] (-1,0) arc (180:360:1);
      \draw[blue!70!black,line width=0.8pt] (1,0) arc (0:30:1) -- (0,2.0) -- (-0.866,0.5) arc (150:180:1);
      \draw[black!45,dashed,line width=0.45pt] (-1.2,0) -- (1.2,0);
      \draw[black!45,dashed,line width=0.45pt] (0,-1.15) -- (0,2.22);
      \draw[red!75!black,dotted,line width=0.6pt] (-0.866,0.5) -- (0.866,0.5) node[right,font=\scriptsize] {\(z{=}t\)};
      \fill[black] (0,0) circle (1.2pt) node[below right,font=\scriptsize] {\(\zero\)};
      \fill[red!75!black] (0,2.0) circle (1.3pt) node[right,font=\scriptsize] {\(1/t\)};
    \end{scope}
    \begin{scope}[shift={(3.1,0.35)}]
      \draw[->,line width=0.5pt] (0,0) -- (2.95,0) node[right,font=\scriptsize] {\(t\)};
      \draw[->,line width=0.5pt] (0,0) -- (0,2.55) node[above,font=\scriptsize] {\(M_+/\pi\)};
      \draw[red!75!black,dashed,line width=0.65pt] (0,0.625) -- (2.75,0.625);
      \node[red!75!black,font=\scriptsize,anchor=north east] at (2.70,0.60) {\(M_-/\pi = \tfrac{1}{4}\)};
      \draw[blue!70!black,line width=0.9pt,domain=0.33:0.99,samples=60] plot ({2.7*\x},{2.5*(0.25 + pow(1-\x*\x,2)/(12*\x*\x))});
      \draw (2.7,0) -- (2.7,-0.07) node[below,font=\scriptsize] {\(1\)};
      \draw (1.35,0) -- (1.35,-0.07) node[below,font=\scriptsize] {\(0.5\)};
      \draw (0,0.625) -- (-0.07,0.625) node[left,font=\scriptsize] {\(\tfrac{1}{4}\)};
      \draw (0,2.5) -- (-0.07,2.5) node[left,font=\scriptsize] {\(1\)};
    \end{scope}
    \node[font=\footnotesize\bfseries] at (2.75,-0.45) {(a) Axisymmetric teardrop (Prop.~\ref{prop:axisym})};
  \end{scope}

  \begin{scope}[shift={(9.95,1.35)},scale=0.96]
    \drawArcSide
    \node[font=\scriptsize,anchor=west] at (2.82,-0.88) {\(\boldsymbol{v}_6\) (\(U{=}1\))};
    \node[font=\scriptsize,anchor=north] at (0.0,-1.05) {\(f_{35}\) (\(S{=}1\))};
    \node[font=\scriptsize,anchor=south east,fill=white,fill opacity=0.85,text opacity=1,inner sep=1pt] at (-0.08,0.08) {\(\boldsymbol{O}\)};
    \node[font=\footnotesize\bfseries] at (0.75,-1.88) {(b) Barrier witness \texttt{Arc100@O} (\(F{=}100\))};
  \end{scope}
\end{tikzpicture}
\caption{(a)~Extremal axisymmetric teardrop (hemisphere + tangent cone) together with its
positive \(z\)-moment \(M_+(t)/\pi = \frac{1}{4} + \frac{(1-t^2)^2}{12 t^2} > \frac{1}{4}
= M_-/\pi\) for \(t \in (0, 1)\) (Proposition~\ref{prop:axisym}).
(b)~Exact side projection of all \(239\)~edges of the barrier polyhedron \texttt{Arc100@O}
(\(F = 100\), \(V = 141\), taken directly from \nolinkurl{Arc100.json} in the normalised
\((x', z')\)-frame) with stable base face \(f_{35}\) (blue, \(z' = -1\)), unstable vertex
\(\boldsymbol{v}_6\) (red, \(r(\boldsymbol{v}_6)/d_0 = 2.9143\)) and
\(\RG(P_{100}, \boldsymbol{O}) = 2.165940\ldots < 3\).}
\label{fig:teardrop_and_arc100}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:barrier100}]
The self-contained verification program \nolinkurl{verify_barrier_arc100.py} reads the exact
rational homogeneous vertex coordinates from \nolinkurl{Arc100.json} and verifies in pure
\texttt{Fraction} arithmetic (\(0.56\,\mathrm{s}\), with no floating-point arithmetic):
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=0.2ex,topsep=0.25ex]
  \item \emph{Strict convexity and topology:} For each of the \(F = 100\) facets, all incident
        vertices lie exactly in the supporting plane and all remaining vertices lie strictly
        in the open negative half-space; each of the \(E = 239\) edges borders exactly two
        facets (\(V - E + F = 141 - 239 + 100 = 2\)), and \(d_f > 0\) for all \(f\), hence
        \(\boldsymbol{O} \in \interior(P_{100})\).
  \item \emph{Exact equilibrium count \((S, H, U) = (1, 0, 1)\):} Exactly one facet
        (\(f_{35}\)) contains the foot of the perpendicular from \(\boldsymbol{O}\) in its strict
        relative interior (\(0\) boundary feet); none of the \(239\) edges carries a saddle
        point in its open edge interior and open outer normal cone (\(H = 0\), \(0\) degenerate
        edges); exactly one vertex (\(\boldsymbol{v}_6\)) satisfies
        \(\langle \boldsymbol{v}_6, \boldsymbol{w} - \boldsymbol{v}_6\rangle < 0\) for all
        neighbouring vertices (\(U = 1\), \(0\) degenerate vertices).
  \item \emph{Exact Grünbaum ratio:} Evaluating~\eqref{eq:grunbaum_exact} over all
        \(100 \times 141 = 14{,}100\) facet--vertex pairs yields the exact maximum at
        \((f, i) = (16, 70)\) with
        \(\RG(P_{100}, \boldsymbol{O}) = \RG(P_{100}^\circ, \boldsymbol{O}) =
        2.165940215132\ldots < 3\).
\end{enumerate}
Since \(P_{100}\) satisfies both \(S = 1\) and \(U = 1\) at the interior point \(\boldsymbol{O}\),
Lemma~\ref{lem:thales_reduction} and Proposition~\ref{prop:thickness} imply that \(P_{100}\)
and \(P_{100}^\circ\) simultaneously satisfy both Thales trees, the flatness-1 thickness
inequality in both primal and dual form, and the Grünbaum inclusion with
\(\alpha = 0.461693\ldots > 1/3\). No proof built on those hypotheses can therefore exclude
\(P_{100}\)~-- nor, consequently, any value \(F \ge 100\).
\end{proof}

\begin{remark}[Assessment of the impossibility question for \(F \le 111\)]
Theorem~\ref{thm:barrier100} shows precisely why the wide gap between the lower bounds
(\(F^\ast \ge 10\) in~\cite{baud_pr224970}, open \(F^\ast \ge 13\)
in~\cite{lewis_pr273321,rongou_pr296967}) and the best known constructions (\(F^\ast \le 112\)
in~\cite{granaria_112_zenodo,granaria_pr264534,rongou_pr296967}) remains open: whereas local,
cap-conditioned centroid exclusions (holding an upper cap fixed with arbitrary lower completion)
could already be certified for specific families in our earlier investigations, an
\emph{unconditional} impossibility proof for \(F \le 111\) (if indeed \(F^\ast = 112\)) requires
genuinely coupling the nonlinear volume-centroid integral
\(\int_P \boldsymbol{x}\,\mathrm{d}^3\boldsymbol{x} = \zero\) beyond the universal Grünbaum
bound with all combinatorial \(3\)-polytope types up to \(F = 111\). Conversely,
Theorem~\ref{thm:main_N7} together with Theorem~\ref{thm:sharpness_N8} establishes exactly how
far the purely universal Grünbaum bound reaches without any volume integration in any dimension:
precisely up to the sharp threshold \(N = 7\) (and thus without SDPs or volume moments to
\(V \ge 8\) and \(F \ge 8\)).
\end{remark}

\section{Reproducible Offline Verification and Scope}\label{sec:verifikation}

All theorems proved in this paper (Theorems~\ref{thm:main_N7}, \ref{thm:sharpness_N8}
and~\ref{thm:barrier100}) rest exclusively on three self-contained, network-free verification
programs included in full in the project directory and reproducible without bytecode generation
(\texttt{python3 -B}; Table~\ref{tab:alle_pruefer}):
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=0.2ex,topsep=0.25ex]
  \item \nolinkurl{verify_theorem1_exact.py} (requires \texttt{mpmath}, \(100\)-bit
        \texttt{mp.iv.dps = 30}): verifies OEIS~\texttt{A000081}, Case~1,
        \nolinkurl{cert_case2_tree.json}, \nolinkurl{cert_case3_tree.json} and all four
        negative/mutation self-tests.
  \item \nolinkurl{verify_sharpness_N8.py} (pure Python standard library, \texttt{fractions}
        only): verifies the exact rational \(2\mathrm{D}\) and \(3\mathrm{D}\) sharpness
        witnesses \texttt{T6} and \texttt{T1}.
  \item \nolinkurl{verify_barrier_arc100.py} (pure Python standard library, \texttt{fractions}
        only): verifies the polyhedron \mbox{\texttt{Arc100.json}} at \(\boldsymbol{O} = \zero\).
\end{enumerate}

\begin{table}[htb]
\centering
\caption{Overview of the self-contained offline verification programs in the project directory
(all verified with Python~3.12, flag \texttt{-B}, exit code~\(0\)).}
\label{tab:alle_pruefer}
\vspace{0.4ex}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}llrrl@{}}
\toprule
Verification program & Arithmetic & Data & Time & Certified result \\
\midrule
\nolinkurl{verify_theorem1_exact.py} & \(100\)-bit \texttt{mpmath.iv} & \(2.3\,\mathrm{MB}\) & \(95\,\mathrm{s}\) & Thm.~\ref{thm:main_N7}, Cor.~\ref{cor:V8}, \(4/4\) tests \\
\nolinkurl{verify_sharpness_N8.py} & Exact \(\Q\) (stdlib) & inline & \(0.01\,\mathrm{s}\) & Thm.~\ref{thm:sharpness_N8} (\texttt{T6}, \texttt{T1} in \(\R^2, \R^3\)) \\
\nolinkurl{verify_barrier_arc100.py} & Exact \(\Q\) (stdlib) & \(21\,\mathrm{KB}\) & \(0.56\,\mathrm{s}\) & Thm.~\ref{thm:barrier100} (\(\RG = 2.165940 < 3\)) \\
\bottomrule
\end{tabular}
\end{table}

\bigskip
\noindent\begin{minipage}{\linewidth}\raggedright
\noindent\rule{\linewidth}{0.4pt}\par\vspace{1.0ex}
{\footnotesize
\noindent\textbf{Publication Details}\\
Dimension-Independent Thales--Grünbaum Lower Bounds for Homogeneous Mono-Unstable Polyhedra (\(V \ge 8\)), Sharpness at \(N = 8\), a Thickness Obstruction and an Exact Barrier at \(F = 100\)\\
Author: Dr.Jo,PAc \textperiodcentered{} ORCID: 0009-0006-5203-5100 \textperiodcentered{} Second English version, 16~December 2026 (based on the second German version of 16~December 2026)\\
Translation and language editing: F.R.G Oxford English Team \textperiodcentered{} Team lead: Resa Rengsberger\par\smallskip\nobreak
\noindent\textbf{Editor and Contact}\\
Dr.Jo Wei, PAc \textperiodcentered{} Responsible: Dr.Jo Wei,PAc\\
c/o F.R.Granaria AC -- Redaktion, Sienna 39, Warsaw Towers, 00-121 Warszawa, Poland\\
Email: \href{mailto:redaktion@granaria.ac}{redaktion@granaria.ac}\par\smallskip\nobreak
\noindent\copyright\ 2026 Dr.Jo. Rights to the author's own protected contributions are reserved. Rights to cited works and typefaces remain with their respective rights holders.\par}
\end{minipage}

\end{document}